\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,graphicx,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={A tenfold gap in cuspidal multiplicity on split E8},
 pdfsubject={Local choices and the multiplicities of cuspidal representations over the rationals}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\R}{\mathbb R}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\scsix}{E_{6,\mathrm{sc}}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\wh}{\widehat}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\prf}[1]{\hyperref[#1]{Proposition~\ref*{#1}}}
\newcommand{\lrf}[1]{\hyperref[#1]{Lemma~\ref*{#1}}}
\newcommand{\thf}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\fr}{\mathfrak}
\newcommand{\wt}{\widetilde}
\newcommand{\NN}{\mathrm{N}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\begin{document}
\begin{center}
{\fontsize{15.7}{19}\selectfont\bfseries A tenfold gap in cuspidal multiplicity on split \(E_8\)\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
We construct families of local representations of split \(E_8\)
over \(\Q\) and ask which combinations occur in the cuspidal
spectrum. At each of \(k\) primes there are nine choices, labelled
by pairs of residues modulo three. We fix the representation
everywhere else. We prove that for some nonnegative integer \(s\)
every combination with label sum zero occurs \(s+1\) times and
every combination with nonzero sum occurs \(s\) times. Thus either
the predicted \(9^{k-1}\) combinations occur once each and no
others occur, or the total multiplicity is at least ten times as large.

Whether \(s\) can be positive remains open. For our parameters
with Galois image \(C_{133}\rtimes C_9\), positive \(s\) would
force a cuspidal representation over the splitting field with
identity Satake class at every finite place and spherical parameter
zero at every real place. We use twisted stabilization, including the
weighted fundamental lemma supplied by Halleck-Dub\'e's preprint.
\end{abstract}

\section{Nine choices at each of two primes}\label{intro}

Can the choice of a local representation at one prime force the
choice at another? We prescribe local components of a cuspidal
automorphic representation of split \(E_8\) over \(\Q\) everywhere
except at \(821\) and \(30347\). At each of these primes we give
nine choices. Which of the \(81\) pairs occur together?

Label the nine choices at each prime by pairs of residues modulo
three. Write \(12\) for \((1,2)\), for example. We expect \(12\)
at \(821\) to occur only with \(21\) at \(30347\). In general
we expect each label \(d\) to occur once, paired with \(-d\).
We prove that all nine predicted pairs occur. If even one of the
other \(72\) pairs occurs, \emph{all} \(81\) pairs must occur,
and the nine predicted pairs must each occur at least twice.

\begin{center}
\includegraphics[width=.94\linewidth]{diagram.pdf}
\end{center}
\noindent
The rows give the choice at \(821\). We have ordered the columns at
\(30347\) by the opposite labels, so the predicted pairs lie on the
diagonal. Each entry counts copies in the cuspidal spectrum. The
only further possibilities are obtained by adding the same positive
integer to every entry of the second table.

\subsection{The statement for any number of primes}

For any number of primes we use this same set of labels
\(D=(\Z/3\Z)^2\). Each combination specifies an irreducible
restricted tensor product. Its multiplicity is the dimension of
the space of equivariant maps into the cuspidal spectrum.

Let \(G\) be split of type \(E_8\) over
\(\Q\), with complex dual \(\wh G\). Let \(K\) be the degree-nine
subfield of \(\Q(\zeta_{37})\). Take
\[
      (n,h)=(133,23)\quad\text{or}\quad (247,42).
\]
The factor \(19\) in \(n\) gives a nine-element orbit.
The other factor removes six roots that would otherwise prevent
regularity (\sect{roots}). Choose a generator \(\sigma\) of \(\Gal(K/\Q)\) and \(k\ge1\)
distinct primes \(p_i>30\) with Frobenius \(\sigma\) in \(K\),
\(p_i\equiv h\bmod n\) and \(p_i\equiv2\bmod 3\).
We call these the \emph{marked primes}. Use a cyclic extension \(F/K\)
of degree \(n\), Galois over \(\Q\), totally ramified above each mark
and unramified at every other finite place. Require \(\sigma\) to act
on \(N=\Gal(F/K)\) by the \(h\)-th power. Fix a generator \(u\) of
\(N\). Such fields exist for every \(k\) (\sect{fields}).

Use arithmetic Frobenius and unitary Satake normalization.
In the standard \(A_8\) subgroup \(\SL_9(\C)/\mu_3\) of \(\wh G\)
take the images of
\begin{equation}\label{tw}
   t=\diag(\zeta_n^{h^j})_{0\le j<9},\qquad
   w\colon (v_0,\ldots,v_8)\longmapsto(v_1,\ldots,v_8,v_0).
\end{equation}
Here \(\zeta_l=\exp(2\pi i/l)\). The parameter \(R\) sends \(u\)
to \(t\) and a lift of \(\sigma\) to \(w\).
At the primes outside \(37,p_1,\ldots,p_k\) prescribe the spherical
representation with Satake class \(R(\Frob_p)\). At infinity prescribe
the spherical representation of parameter zero. At \(37\) take the
normalized principal series obtained by diagonalizing \(R\) on the
cyclic decomposition group and applying local reciprocity. Its
characters on units (the angular characters) are the nine powers of
one character of order nine. Its inducing character is trivial on
the cocharacter lattice evaluated at \(37\).

At \(p_i\) use the regular depth-zero representations constructed in
\sect{markings}. They come from the same tame character on an
unramified elliptic torus at that prime. The nine ways of embedding
this torus up to rational conjugacy label the choices. Use the
hyperspecial origin and the two characters in \eqref{ab} at every
mark. In comparing the labels use the \emph{same} \(u\) in all the
inertia quotients.

\begin{theorem}\label{main}
For the data just specified let \(m(d_1,\ldots,d_k)\) be the
cuspidal multiplicity on \(G(\A_\Q)\) of the indicated local choices.
There is a nonnegative integer \(s\), depending on the fixed data
but independent of the choices \(d_i\in D\), such that
\begin{equation}\label{law}
      m(d_1,\ldots,d_k)=\one_{\{d_1+\cdots+d_k=0\}}+s .
\end{equation}
In particular the sum of the multiplicities is \(9^{k-1}(1+9s)\).
\end{theorem}

Every prefix of \(k-1\) labels has a unique completion with sum zero.
This explains the first factor. For example, at \(821,30347,89399\)
the total is \(81\) or at least \(810\). The theorem determines all
differences of multiplicities. To establish the predicted formula it
would suffice to exclude \emph{one} tuple of nonzero sum.

\subsection{Where an extra copy would have to occur}\label{obstruction}

A second result puts a restriction on the missing integer. Over \(K\)
the parameter lands in a split dual torus \(\wh T\), so class field
theory gives a character \(\chi_T\) of the split adelic torus,
trivial on its rational points. For \(j\mid n\) let \(D_j\) be the
intermediate field of degree \(j\) over \(K\), and put
\[
    \chi_j=\chi_T\circ\NN_{D_j/K},\qquad
    U_j=\Hom_{G(\A_{D_j})}
    \big(I(\chi_j),L^2_{\rm cusp}(G(D_j)\backslash G(\A_{D_j}))\big).
\]
Here \(I\) means normalized Borel induction at finite places and its
spherical constituent at each real place. We use the unitary realizations. A torus
character gives Eisenstein series in the usual way. For a copy to count in \(U_j\), it must occur
\emph{discretely} and all its proper constant terms must vanish.

\begin{theorem}\label{fieldsresult}
For every \(i\mid j\mid n\), the multiplicity space \(U_j\) has a
field action specified in \sect{secondcyc} with
\[
       \dim U_j^{\Gal(D_j/D_i)}\ \ge\ \dim U_i\ \ge\ s .
\]
In particular, if \(s>0\), there is a cusp over \(F\) with spherical
parameter zero at every real place and identity Satake class at
every finite place.
\end{theorem}

At a finite place the identity Satake class corresponds to normalized
induction of the trivial character of the torus. The constant functions
have a different Satake class. For \(n=133\), the following table gives
the orders of the poles at one of the incomplete adjoint Euler products
of the representations required by \thf{fieldsresult} if \(s>0\).
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Degree over \(\Q\)&9&63&171&1197\\
Order of the torus image&133&19&7&1\\
Order of the pole&8&14&80&248\\
\bottomrule
\end{tabular}
\end{center}
These orders follow by counting roots (\sect{polesend}). An upper bound of
\(13\) on the pole order for cusps in degree \(63\) would suffice for this
family. We know no applicable bound. In particular we do not infer
a contradiction from the pole of order \(248\).

\subsection{How one coefficient determines seven others}\label{strategy}

A count on a smaller group can detect variation in \(m\).
To see what information we need, first suppose the multiplicity
only depends on the sum \(d\) of the labels. Write it as \(M(d)\).
A character \(\kappa\) of \(D\) assigns a cube root of unity
to each label and takes sums to products. Form
\[
                  B_\kappa=\sum_{d\in D} M(d)\,\kappa(d).
\]
Adding one copy at every \(d\) changes only \(B_1\).
If we could show \(B_\kappa=1\) for the other eight characters,
Fourier inversion would give exactly \eqref{law}.

In fact it suffices to put all eight numbers in the real interval
\([0,1]\) and prove that \emph{one} is positive. Each belongs to
\(\Z[\zeta_3]\), whose real elements are integers. Moreover all nine
coefficients reduce to the same number modulo \(1-\zeta_3\), since
all the character values reduce to one. This congruence distinguishes
zero from one.

The difficult part is getting a bound as small as one. In ordinary
endoscopy the eight characters divide into six giving a group of type
\(A_8\) and two giving a group of type \(E_6+A_2\).
The comparison turns the coefficients into nonnegative traces.
Cyclic comparison over \(K\) bounds each trace by a sum over torus
characters. At first sight this still leaves six possibilities on one
group and two on the other. Full inertia at just one mark distinguishes
them. A second mark can only accept the same choice or kill the term.
This is also why the multiplicity depends only on the sum.
The one positive coefficient comes from automorphic induction on
\(\GL_9\).

The proof of \thf{main} ends in \sect{congruence}.
For \thf{fieldsresult} we repeat the cyclic comparison on \(G\) itself.
Here we cannot eliminate the cuspidal term upstairs. Instead it
measures the possible error downstairs. The final change of field
has a different difficulty. We have lost the local test that removed
proper endoscopic groups. We match their contributions one by one.

\subsection{Scope and antecedents}\label{background}

For this parameter the common centralizer of \(t,w\) in \(\wh G\)
is a group of order nine. Taking invariants in the tensor product
of its one-dimensional labels gives the zero-sum prediction.
We use this as motivation. No global classification of \(E_8\)
packets is assumed. Takanashi \cite[Theorems~0.2, 32.1, 33.1]{Tak}
proves multiplicity formulas for \(G_2\) including the contribution
from \(\PGL_3\), and uses integrality in
\cite[(30.2)--(30.3)]{Tak}. For twisted vanishing and triality see
Gan--Shin--Takanashi \cite[Theorems A and B]{GST}.

Our earlier paper \cite[\S\S4--8]{E6} used two projections of nine
multiplicities at one prime to force a nonzero contribution on a
second endoscopic group. Its application to \(E_6\) used a further
split ramified prime. Here the only ramification is at the inert
marks and \(37\). We bound the two endoscopic contributions by the
same method. The resulting equality of all eight coefficients
controls actual multiplicities for any number of marks. The second
theorem uses a comparison without a cuspidal test place, unlike
the setting of Labesse \cite[\S\S3.6, 4.5]{Labesse}.

We invoke the stabilized discrete trace formula, with the
normalizations and external inputs specified in \sect{stabilization}.
In particular both theorems use the twisted weighted fundamental
lemma in sufficiently large residue characteristic. This input uses
Halleck-Dub\'e's preprint \cite[\S1.14]{HD}. We take its results as
external theorems. The proof below can equally be read conditional
on this input.

\section{The fields and the nine local choices}\label{setup}

\subsection{Constructing the fields}\label{fields}

In both cases \(n=19l\), with \(l=7\) or \(13\).
The orders of \(h\) modulo \(19,l\) are nine and three respectively.
Thus \(h-1\) is invertible and \(1+h+\cdots+h^8=0\bmod n\).
This proves the determinant assertion in \eqref{tw}. Also, the
ninth power of any lift of \(\sigma\) lies in \(N^\sigma=1\).
Hence the group is \(C_n\rtimes C_9\), and \(wtw^{-1}=t^h\)
gives a faithful representation after passage to \(\wh G\).
Changing the lift conjugates the representation by a power of \(t\).
At \(37\) the single prime of \(K\) is fixed by \(\sigma\), so
its Frobenius in \(N\) is trivial. Moreover \(37\) is a local norm
from \(K\), by taking the norm in stages of \(1-\zeta_{37}\).
The extension is totally real since its Galois group has odd order.

Here are details ensuring that the hypotheses impose no bound on \(k\).
The conductor--discriminant formula gives \(\lvert\mathrm{disc}(K)\rvert
=37^8\), and \(K\) has class number one. We recall the small certificate
of \cite[Appendix A]{E6}. Write \(D_0=\langle 2^9\rangle\bmod37\)
for the order-four subgroup in this paragraph only. The nine periods
\(\sum_{a\in 2^iD_0}\zeta_{37}^a\) form a rational basis. The
Minkowski bound has integer part \(1755\). For each of the 31 possible
prime ideal norms \(p^f\) up to that bound the accompanying calculation
gives an integral combination of periods of absolute norm \(p^f\).
Its ideal is prime since every prime above \(p\) has norm \(p^f\).
Conjugation gives all such primes. Run \texttt{python3 -IB verify.py}
in the accompanying \texttt{checks/} directory for this and the
remaining finite calculations.

Prescribe \(\sigma\) on \(K\), the power \(h\) on \(\mu_n\), and
inversion on \(\mu_3\). These prescriptions are compatible since the
conductors are coprime. The resulting automorphism has order 18.
After adjoining \(n\)-th roots of a set of generators of the units of
\(K\), we can lift it with order 18. Indeed the kernel has exponent
dividing \(n\), so raise any lift to a power divisible by \(n\) and
congruent to one modulo 18. By Chebotarev we can choose any number
of distinct primes with this Frobenius up to conjugacy, avoiding
all excluded primes. All the units are \(n\)-th powers in residue
degree 18, hence in degree nine by taking the quadratic norm.

At each such prime use a surjection from the multiplicative residue
group to \(\Z/n\Z\). The sum kills the units and defines a ray class
quotient by the class number calculation. Each summand transforms
under \(\sigma\) by multiplication by \(h\). The quotient therefore
gives the required \(F\), with full inertia at every mark.
We use characters on \emph{local units} throughout. Describing the
ray character on a principal ideal by its generator would introduce
the inverse residue character.

\subsection{The two examples}

For \(821,30347,89399\) the residues modulo \(37,133,3\) are
\(7,23,2\), respectively. The class of \(7\) generates
\(\Gal(K/\Q)\). Here we must cancel a unit obstruction rather than
assume it vanishes. Set
\[
                 e=\prod_{a\in\{1,6,31,36\}}(1+\zeta_{37}^a).
\]
This is a unit of \(K\). For every one of the three primes \(p\)
and \(\ell=7,19\), the calculation in \texttt{verify.py} gives
\(e^{(p^9-1)/\ell}\ne1\) in the residue field. It computes modulo
\(\Phi_{37}\) and \(p\). The element belongs to the common degree-nine
subfield, so the test is independent of the prime chosen over \(p\).

Normalize each residue surjection by giving \(e\) the value one.
Their restrictions to the global units agree. Indeed by the logarithmic
embedding the characteristic polynomial on free units is
\((X^9-1)/(X-1)\). Modulo each \(\ell\) the relevant eigenspace of
linear functionals has dimension one by separability, and evaluation
on \(e\) fixes the scalar. Torsion contributes nothing. Thus the
coefficients \((1,-1)\) for the first two primes and \((1,1,-2)\)
for all three give the asserted quotients. Each coefficient is
invertible modulo \(133\).

\subsection{Two centralizers on a common torus}\label{roots}

Use the sum-zero space in \(\R^9\), with coordinates indexed from
zero. Following \cite[\S2.1]{E6}, put
\[
  v_I=\sum_{j\in I}e_j-\tfrac13\one,\quad |I|=3,\qquad
  L=\{x\in\Z^9:\textstyle\sum x_j=0\}+\Z v_{\{0,1,2\}} .
\]
The index-three extension of the \(A_8\) lattice is even unimodular.
Its roots are the 72 differences and the 168 signed \(v_I\).
We identify the character and cocharacter lattices with \(L\).
The difference roots then give the intermediate isogeny type
\(\SL_9/\mu_3\).

The entries of \(t\) are distinct already on its order-19 part.
For that part the only trivial triple roots are
\(\pm r_i\), where \(r_i=v_{\{i,i+3,i+6\}}\), \(0\le i<3\).
Indeed the zero sums of three distinct powers of \(4\bmod19\)
are precisely these index triples, by listing the 84 triples.
On the order-\(l\) part the sums for these indices are \(3h^i\ne0\).
Thus \(t\) is regular. Its Weyl stabilizer is trivial since semisimple
centralizers in \(\wh G\) are connected \cite[\S2.8]{St}.
Consequently the centralizer of the whole parameter is
\(\wh T^w\), of order \(|\det(1-w)|=9\). Two independent generators are
\begin{equation}\label{ab}
        a=[\zeta_9 I_9],\qquad b=[\diag(\zeta_3^j)_{0\le j<9}],
\end{equation}
where brackets indicate passage modulo \(\mu_3\). Write
\[
 H=\SL_9/\mu_3,\qquad J=(\scsix\times\SL_3)/\mu_3 .
\]
Their dual groups are \(C_{\wh G}(a)\) and \(C_{\wh G}(b)\).
Indeed the roots trivial on \(a\) are precisely the differences.
For \(b\) we have the six roots \(\pm r_i\) of type \(A_2\), orthogonal
to the 18 differences within residue classes modulo three and the 54
signed triples meeting all three classes. The latter 72 roots form
\(E_6\). Its root lattice and that of \(A_2\) have determinant
three each. The index-three extension glues their discriminant groups
diagonally since neither factor alone admits an integral extension
of that index. These descriptions hold also for the dual root data.

The other characters \(a^i b^j\) with \(i\ne0\) are conjugate to \(a\).
For example the two reflections in \(r_0,r_1\) generate the
\(A_2\) Weyl group, and their product rotates the three lines
through \(a,ab,ab^2\). This follows by applying the reflections to
the two exponent functions \(x\mapsto-3x_0,\sum jx_j\bmod3\)
on \(L\). Inversion belongs to the \(E_8\) Weyl group.
Thus the eight nonidentity elements give six of type \(H\) and two
of type \(J\). The calculation also follows by the root counts in
\texttt{verify.py}. For either type the stabilizer of a defining
element in \(W_G\) is \(W_Y\), where \(Y=H\) or \(J\).

\subsection{From a label to a representation}\label{markings}

Fix a mark \(p\). Let \(T_w\) be the unramified torus with cocharacter
lattice \(L\) and Frobenius \(w\), elliptic because \(w\) has no
fixed real direction. At this place the decomposition group is the
whole Galois group. Fix a place above \(p\) and identify the local
inertia quotient with \(N\). The character on split torus units over
the unramified extension of degree nine is given by reciprocity
followed by \(u\mapsto t\). Since \(w(t)=t^p\), this character
factors through the torus norm on the residue fields, giving the
finite character \(\theta_p\) on \(T_w(\F_p)\). The norm assertion
is proved in \sect{finite}. The ambiguity of a Frobenius conjugate
acts by powers of \(w\) and has no effect on the label group.

Choose a hyperspecial reference embedding of this torus.
Marked embeddings in its stable class, up to rational conjugacy,
form a torsor under
\[
   H^1(\Q_p,T_w)= L/(1-w)L=D,\qquad
   \langle d,a\rangle=\zeta_3^{d^{(1)}},\quad
   \langle d,b\rangle=\zeta_3^{d^{(2)}}.
\]
Here we used Tate--Nakayama, the triviality of \(H^1(\Q_p,G)\)
and the duality with \(\wh T^w\). Take the reference for zero.
The construction below gives all nine embeddings explicitly.

Let \(\varpi^\lambda\) act by translation through \(-\lambda\).
For a representative \(d\in L\) put \(v=(w-1)^{-1}d\).
The element \(n_v=\varpi^d\dot w\) fixes \(v\), where the dot
denotes a Chevalley lift. The minimal facet containing \(v\) is
preserved type by type, and the fixed point is unique. Thus \(v\)
is a vertex. Write \(P_v\) for the connected parahoric, \(P_v^+\)
for its pro-unipotent radical and \(L_v\) for its split reductive
quotient. Its roots have integral value on \(v\). In this quotient
\(n_v\) represents \(w\), up to torus signs, by multiplying the
affine simple reflection lifts at \(v\). The translation part of
the product is determined by the fixed point.

Over the completed maximal unramified field solve
\(g_v^{-1}\varphi(g_v)=n_v\) in the parahoric by Lang's theorem
and successive lifting. Conjugating the split torus by \(g_v\)
gives the embedding. Relative to zero the cocycle has valuation
\(w^{-1}d\), which equals \(d\) in the coinvariants. We use the
resulting sign convention at all marks.

\begin{lemma}\label{types}
Inflate the Deligne--Lusztig character \(R_{T_w}^{\theta_p}\) at
this vertex and compactly induce its representation from \(P_v\).
The nine resulting representations \(\pi_{p,d}\) are irreducible,
supercuspidal and pairwise inequivalent. The test \(f_{p,d}\)
given by the conjugate inflated character against \(P_v\)
probability has trace one on \(\pi_{p,d}\) and zero on every
other irreducible. It acts by zero on every proper induction.
\end{lemma}

\begin{proof}
The torus is elliptic in the quotient. Regularity even in \(W_G\)
gives general position and nontriviality on the coroot norms.
The sign is positive since the split ranks are eight and zero.
Deligne--Lusztig \cite[\S\S5,8,9]{DL} gives an irreducible cuspidal
character. Apply the regular depth-zero construction of
DeBacker--Reeder \cite[\S\S4.3--4.6, Lemma~4.5.1]{DR}.
The length-zero stabilizer and the center of \(G\) are trivial.
Any identification of two marked pairs would give a Weyl element
preserving the split character. It must be one, leaving the same
rational embedding class. Frobenius reciprocity and character
orthogonality give the trace statement with the indicated probability.

For the operator assertion restrict the induction to the parahoric.
For each double coset choose an apartment through the vertex and the
parabolic direction. Root groups in the inducing radical map onto
the radical of a proper parabolic of the vertex quotient, since the
vertex roots span the apartment. This rules out the cuspidal type
on every coset. The same argument applies to the hyperspecial
cuspidal tests on the smaller groups used below.
\end{proof}

\section{Comparison conventions}\label{stabilization}

Three comparisons enter the proof. We first work over \(\Q\) and
transfer from \(G\) to \(H\) or \(J\). Next we compare each of the
smaller groups with itself over \(K\), after adding a split central
torus. Finally we compare \(G\) over successive fields. We record
the inputs common to these calculations, in particular which
spectral distribution and which measures we use.

\subsection{The discrete distribution}

We use ordinary stabilization as in Arthur
\cite[(29.29), Corollary~29.10]{Arthur}, \cite{AIII}, and the
fixed-character identity of M\oe glin--Waldspurger
\cite[\S8.1, (2)]{MWX}, including for cyclic restriction of scalars.
In the latter case \(\wt R\) is the component of a generator of
the cyclic permutation acting on a restriction of scalars \(R\).
The twisting character is trivial. In functional notation the
identity we use is
\begin{equation}\label{stab}
 I_{\rm disc}^{\wt R}(\nu,c;f)=
 \sum_{\mathfrak e}\iota(\wt R,\mathfrak e)
   \sum_{(\nu',c')\mapsto(\nu,c)}
       S_{\rm disc}^{\mathfrak e}(\nu',c';f^{\mathfrak e}).
\end{equation}
The outer sum runs over relevant elliptic data up to equivalence.
The indices are an infinitesimal character and a system of spherical
Hecke characters outside a fixed finite set. We use the stable
discrete distribution on the right. Replacing it by an actual
cuspidal trace requires a separate argument.

The weighted input to \eqref{stab} is the twisted weighted fundamental
lemma of \cite[\S4.4]{MWII}. We use the standard and nonstandard
Lie algebra results of \cite[\S1.14]{HD}, with change of
characteristic \cite[\S\S7.3, 8.7]{WalChange} and Waldspurger's
weighted reduction as identified in \cite[\S4.4, reference 15]{MWII}
and \cite[Hypothesis H1]{Shin}. To clarify the reference, the
bibliography key Wal11 in \cite[\S1.14]{HD} gives a different title.
The weighted reduction cited in Part II is Theorem~3.8 of
\emph{\`A propos du lemme fondamental pond\'er\'e tordu} (2009).
Only sufficiently large residue characteristics are needed for
this input. The exceptional places can be included in the finite
test set. At small ordinary places we still use the \emph{unweighted}
spherical algebra theorem, including its twisted version
\cite[\S\S1.2--1.3]{LMW}, \cite[pp.~1--3]{LWT}.

Use the discrete formula of Labesse--Waldspurger
\cite[Proposition~14.3.2]{LW}, on the quotient by the connected
positive real split center. Besides the discrete spectrum of the
whole group it includes normalized inductions from discrete data of
proper Levis \(M\), with global intertwining operators for returning
relative Weyl elements \(v\). A return identifies the inducing
representation after applying the field action and the Weyl element.
Only regular returns contribute, with no fixed vector on
\(\fr a_M/\fr a_{\wt R}\). For one representative per conjugacy
class of Levis the weight per return is
\begin{equation}\label{weyl}
 \frac{1}{|N_R(M)(\Q)/M(\Q)|}\,
 \frac{1}{|\det(1-v\mid\fr a_M/\fr a_{\wt R})|},
\end{equation}
with the base field substituted for \(\Q\) as appropriate and the
field action included in \(v\). Here \(\fr a\) denotes the real space
of split central directions. For restriction of scalars of a split
torus the rational split space has the original rank.

There is a discrepancy worth recording. The summary in the linked
text of \cite[\S5.1, p.~72]{MWX} displays \(w(M)\) in the numerator.
We use its reciprocal as in \cite[p.~228]{LW}. Indeed in the first
sum of Proposition~14.3.2 each standard Levi in the orbit carries
the ratio of its internal Weyl order to the ambient order. The orbit
size is the ambient order divided by the order of the normalizer
of that Levi in the Weyl group. Their product is precisely the
reciprocal in \eqref{weyl}. For the torus this divides by one
rational Weyl order.

We keep spherical real type and infinitesimal character zero. A
residual term induced with a nonzero real exponent cannot occur.
Indeed restriction of its infinitesimal character to the inducing
split center would have nonzero real part. An exponent zero there
cannot give a square-integrable residue from a proper cuspidal
support, by the strict constant-term criterion
\cite[\S\S7--8]{Arthur}. The same argument applies inside Levis.
The real inducing type must be spherical by compact restriction,
and its parameter is zero. The remaining proper terms in
\eqref{weyl} thus come from unitary cuspidal data.

We always vary test functions at a fixed compact open level.
Finiteness of the discrete spectrum at fixed level and infinitesimal
character, applied also in the inducing Levis, gives finite lists.
The regularity in \eqref{weyl} leaves no continuous variable.
One may separate finite lists by interpolation on the spherical
algebra, or sum the fixed-index identities directly. Include the
images of the endoscopic lists even when absent from the initial
spectrum. In a cyclic comparison a downstairs Satake class \(c_p\)
maps at a place of residue degree \(f\) to \(c_p^f\), by multiplying
around the Frobenius cycle. The inner sum in \eqref{stab} keeps
\emph{every} preimage, once per system.

\subsection{Transfer factors and measures}\label{measures}

Use compatible split pinnings, direct Weil sections for the split
data, and transport Haar measures on centralizing tori. On a regular
split pair the splitting invariant is trivial, the split character
data can be trivial and the direct section introduces no character.
The virtual difference of split Cartan modules in ordinary
Whittaker normalization is zero. With raw orbital integrals the
factor is the square root of the ratio of Weyl discriminants, with
the source in the numerator. With discriminant-normalized integrals
it is one. The absolute product can be checked on a common rational
split regular pair independently of test supports, by
\cite[(4.1), Lemma~4.3 and \S7]{AI}. The discriminant factors have
product one. This fixes a sign that matters in the Fourier argument.

For cyclic transfer take the direct centralizer identification with
the torus of the norm. We spell out the conversion from
\cite[\S2.4]{MWI}. For a field cycle of degree \(c\) the determinant
on root spaces is the norm determinant. On the torus modulo its
fixed part the extra determinant is \(|c|_v^r\), where \(r\) is
the torus rank. Its square root times \(d(\theta)^{1/2}\) in that
reference gives \(|c|_v^r\). The map from fixed torus to coinvariants
is \(c\)-th power in product coordinates. Transport of centralizer
density under its differential divides the raw twisted integral by
\(|c|_v^r\) relative to our identification. Thus these factors cancel,
also at residue characteristics dividing \(c\). The separate index
of valuation lattices at a totally ramified place will remain.
For the full norm datum the additional pairing is trivial
\cite[Appendix A.1]{KottAppendix}, \cite[\S5.6]{KS}. We use the
correction to the conventions of \cite{KShe} throughout. A split
rational norm pair can again be chosen off all root equalities,
which fixes the global product of the local scalars.

At the real places the extensions split completely. Change variables
successively in the twisted orbital integral to get ordinary
convolution around each cycle. Use spherical functions with transform
one at zero. For ordinary split endoscopy restrict the spherical
transform on the common Cartan to the smaller Weyl group. To see
this, apply spherical Paley--Wiener and Shelstad's converse tempered
transfer \cite[Theorem~5.1]{ShelII}. Triviality on the compact Weil
kernel is detected by the dual inclusion. In that case the parameter
has connected torus closure, the component pairing is trivial
and the spherical line contributes once \cite[\S11]{ShelIII}.
Other tempered tests vanish on both sides. Holomorphic continuation
gives the transform identity. With auxiliary central data for the
direct section the extra character is trivial, and one can pass
modulo the auxiliary split central torus by Hilbert 90. For a
positive real split center we use the fixed trivial split character,
normalizing the real transform there to one.

\section{How to fix the component at a ramified prime}\label{translations}

Prescribing a character on units alone leaves its values on
uniformizers free. We will use translations in \emph{all} lattice
directions to recover those values, keeping the compact level
fixed. We first explain ordinary transfer, then the changes for a
totally ramified cyclic extension.

\subsection{Regular translations}

Work over a local field with residue cardinality \(q\) in a split
group with Borel \(B=TU\). Let \(T_0\) be the compact torus and
\(T_1\) its principal congruence subgroup. Give \(T_0\) and the
Iwahori \(I\) volume one in their respective groups. Write
\(I^+\) for the pro-unipotent radical. For strictly dominant
cocharacter \(\nu\), \(t_\nu=\nu(\varpi)\),
\(a_\nu=\langle\rho,\nu\rangle\) with \(\rho\) half the sum of
positive roots, and \(\xi\) a character of \(T_0/T_1\), use
\begin{equation}\label{translation}
          f_{\nu,\xi}(i^{-1}t_\nu u i)=q^{-a_\nu}\xi(u)^{-1},
          \qquad i\in I,\quad u\in T_0,
\end{equation}
and zero elsewhere.

\begin{lemma}\label{jacquet}
The normalized orbital integral at \(t_\nu u\) is \(\xi(u)^{-1}\).
Transfer from \(G\) to \(Y=H,J\) is the sum of the tests
\(f^Y_{v\nu,v\xi}\) over \(v\in W_Y\backslash W_G\), choosing
representatives taking the positive chamber into the positive
\(Y\)-chamber. On a finite-length representation \(V\) the trace is
\begin{equation}\label{jac}
    \sum_{\mu|_{T_0}=\xi} [r_B V:\mu]\,\mu(t_\nu),
\end{equation}
where \(r_B\) is the normalized Jacquet module.
\end{lemma}

\begin{proof}
We include the argument of \cite[\S5]{E6} to specify the measures.
Regular valuation makes the transporter \(TI\) and determines \(u\).
The discriminant has square root \(q^{a_\nu}\). All matching tori
are split and each stable class is rationally unique. The chamber
sum therefore follows from \sect{measures}. The summand uses
\(q^{-\langle\rho_Y,v\nu\rangle}\). This exponent varies with the
chamber. The fixed-subsystem length assertion in the unnumbered lemma
of \cite[\S2.1, p.~55]{LM} fails in this setting, as the example of
\cite[\S5.1]{E6} shows. Computing the discriminant in each receiving
chamber avoids that assertion.

For a fixed \(u\bmod T_1\), the conjugation map from
\((T_1\backslash I^+)\times T_1\) sending \((i,z)\) to
\(i^{-1}t_\nu uz i\) is injective. Its absolute root Jacobian is
\(q^{2a_\nu}\), by pairing opposite roots. This gives the volume
of \(I^+t_\nu u I^+\) by Iwahori decomposition. The image is compact,
so equals that double coset. Hence on \(I^+\)-invariants the test acts
by \(q^{a_\nu}e_{I^+}V(t_\nu)\) times the commuting projector onto
\(\xi\), where \(e\) denotes probability averaging.

For clarity, the quotient map from these invariants to
\((V_U)^{T_1}\) identifies the averaging translation with \(t_\nu\).
Indeed factor the Iwahori average in the order \(U,T,\bar U\).
The translate is fixed by the last two groups and the first
disappears in coinvariants. A vector mapping to zero is a finite sum
of unipotent differences, killed by averaging over
\(t_\nu^{-m}(U\cap I^+)t_\nu^m\) for large \(m\). This kills it by
a power of the averaging translation, which is invertible by the
pro-\(p\) Iwahori relations over \(\C\)
\cite[Theorem~2.3]{Vig}. For surjectivity lift a \(T_1\)-fixed
coinvariant, average over \(T_1\), then translate far enough for
\(\bar U\cap I^+\) to fix the lift. The image is finite dimensional
and stable under \(t_\nu\), thus also under its inverse.
Finally \(\delta_B(t_\nu)^{-1/2}=q^{a_\nu}\), giving \eqref{jac}.
This identification also works for the Iwahori of an alcove elsewhere
in the same apartment, using its own root depths.
\end{proof}

The trace is a finite sum of characters of the cocharacter lattice.
The trace of a triangular action counts diagonal characters with
their multiplicities. We extract the coefficient of the trivial
character, called the \emph{constant coefficient} below. This forces
the selected torus character to take value one on the chosen
uniformizer lattice. Indeed a strictly dominant cone contains a
translate of each finite set of lattice shifts. For a chosen character,
successively subtract translates with scalars killing each competitor
but retaining the chosen one. This proves independence on the cone.
A single ray need not suffice. We include central directions and
use the product lattice if there are several places.

\subsection{Transfer across a totally ramified extension}\label{ram}

Let \(B'/A'\) be totally tamely ramified cyclic of degree \(c\)
with generator \(\tau\). Choose \(\Pi\) above and
\(\varpi=\NN\Pi\) below. In the twisted version of
\eqref{translation} replace \(i^{-1}t_\nu ui\) by
\(i^{-1}\nu(\Pi)u\tau(i)\). Use an upper character \(\xi'\)
of compact torus units trivial on \(\ker\NN\), and assume it
is trivial on principal units.

\begin{lemma}\label{ramlemma}
For the full norm datum the transfer is the sum of
\(f_{\nu,\xi}\) over the distinct extensions downstairs with
\(\xi\circ\NN=\xi'\) on units. There are \(c^{\rank T}\)
extensions. For a split endoscopic inclusion with trivial extra
pairing on these tori, apply the chamber sum of \lrf{jacquet}
to the result.
\end{lemma}

\begin{proof}
The upper double coset has the same parametrization modulo the
compact torus action
\((i,u)\mapsto(zi,zu\tau(z)^{-1})\).
Norming first forces an identifying conjugator into the torus
by strict dominance. Its compact part gives this action.
For each pair of opposite roots the determinant of the twisted
conjugation differential is the product of
\(1-\alpha(\nu(\varpi)\NN u)\) for those two roots, in absolute
value. The torus variable supplies the identity differential
after taking the quotient. Hence the total Jacobian is
\(q^{2a_\nu}\), giving surjectivity as before. The same holds
with \(I^+,T_1\) and a fixed residue \(u\), since \(\tau\) acts
trivially on the residue field.

Conjugators into the support lie in \(T(B')I\), and the fixed
centralizer is \(T(A')\). With compact torus units of volume one,
the quotient counts valuations modulo \(c\) in each direction.
The raw integral is therefore \(c^{\rank T}q^{-a_\nu}\xi'(u)^{-1}\)
over a norm unit, and zero off the norms. Hilbert 90 gives a single
twisted class there. This is exactly the sum of the downstairs
values by character orthogonality. Tameness makes the norm surjective
on principal units. Apply \sect{measures} and the ordinary
discriminant computation for the final assertion.
\end{proof}

The upper operator is the translation followed by the field action.
On the selected angular spaces the field action commutes with
translations, since \(\tau(\Pi)/\Pi\) has norm one. Thus the same
coefficient extraction works on its eigenspaces. When \(\xi'=1\)
the upper test is the ordinary Iwahori double coset with its
normalizing factor, followed by \(\tau\). Below it we must include
all characters of the compact norm quotient. For a full induction
meeting these conditions the sum of the multiplicities in
\eqref{jac} is \(|W|\) by the geometric lemma \cite[\S2.12]{BZ}.
We divide by \(|W|\) for this test. Above, the field operator in
the natural model fixes the finite flag basis since the residue
extension is trivial. This normalization therefore gives one on
the selected full induction, also in the twisted trace.

\section{The ordinary comparison gives positivity}\label{ordinary}

\subsection{The systems that must be kept}

The parameter \(R\) supplies one system \(\lambda_0\) over \(\Q\).
Before bounding its multiplicities we must allow other systems that
become indistinguishable over \(K\). At every ordinary prime \(p\)
(outside \(37\) and the marks), let \(f_p\) denote the residue degree
in \(K\). Allow any spherical class \(c_p\) satisfying
\begin{equation}\label{rootscondition}
               [c_p^{f_p}]=[R(\Frob_p)^{f_p}].
\end{equation}
At \(37\) allow any compact character \(\xi_\lambda\) of the split
torus trivial on norms of units from \(K\), extended to be trivial
on cocharacters at \(37\), up to \(W_G\). Keep the original real
component. Such data define \(\lambda\), and \(m_\lambda\) is the
multiplicity array with those data and the same nine choices at
each mark. We only need the finite supporting lists of \sect{stabilization},
including \(\lambda_0\) even if its array were zero.

These finite local inductions on \(G\) are irreducible. The classes
in \eqref{rootscondition} have finite order. At \(37\) the parameter
also has cyclic image. In the split unitary principal-series
criterion \cite[\S3]{Keys}, the stabilizer is generated by the
reflections on which the coroot character is trivial, since the
dual centralizer is connected. This gives trivial intertwining
quotient. The same argument applies to the finite local factors
of \(I(\chi_j)\).

For \(\boldsymbol\kappa\in(\wh T^w)^k\) use the convention
\[
  \wh m_\lambda(\boldsymbol\kappa)=
     9^{-k}\sum_{\mathbf d\in D^k} m_\lambda(\mathbf d)
          \prod_i\langle d_i,\kappa_i\rangle .
\]
We write \(1\) for a trivial frequency, including the trivial tuple.
We will prove the following bound in \sect{bound}.
\begin{equation}\label{goal}
 0\le9\sum_\lambda\wh m_\lambda(\boldsymbol\kappa)\ \le\
 \begin{cases}
   1&\kappa_1=\cdots=\kappa_k,\\
   0&\text{otherwise},
 \end{cases}
 \qquad \boldsymbol\kappa\ne1 .
\end{equation}
The factor nine converts the Fourier \emph{average} over \(D^k\)
to the sum on \(D\) in \sect{strategy} once the off-diagonal
coefficients vanish. We first show that every summand is nonnegative,
so no cancellation among different preimages can conceal a coefficient.

\subsection{Two projections at each mark}\label{two}

Apply \eqref{stab} to the product of the tests
\[
                f_p^\kappa=\frac19\sum_{d\in D}
                      \langle d,\kappa\rangle f_{p,d}.
\]
The following gives the multi-prime form of \cite[\S4]{E6}.
Use \(\epsilon_H=a,\epsilon_J=b\).

\begin{lemma}\label{projection}
A nontrivial tuple containing a trivial entry or entries of different
proper types has zero Fourier coefficient. If all entries have the
same proper type \(Y\), the contribution is from the split datum
\(Y\) alone, with coefficient \(1/3\). At \(p\) choose \(x\in W_G\)
with \(x\kappa=\epsilon_Y\). The transferred type is the hyperspecial
type with torus and inertia transported by \(x\). In the stable
distribution one may replace this test by the mean of three adjoint
translates. With that mean the stable distribution equals the ordinary
cuspidal trace.
\end{lemma}

\begin{proof}
By Kazhdan--Varshavsky \cite[\S\S1.2.6, 2.2.2--2.2.6]{KV}
the ramified transfers vanish. The hypotheses at the marks hold
since \(p>30\), the Coxeter bound, and \(p\nmid |W_G|\).
For each unramified target embedding let \(\lambda'\) be the defining
dual element transported back to the marked torus. The two source
reference embeddings agree in the hyperspecial normalization.
The moving pair has invariant \(\langle d,\lambda'\rangle^{-1}\)
by \cite[\S1.2.6(iii)]{KV}, so its coefficient after averaging is
\[
       \tfrac19\sum_d\langle d,\kappa(\lambda')^{-1}\rangle
       =\one_{\lambda'=\kappa}.
\]
Section 2.2.4(a) of that paper uses the actual parahoric volumes.
No ratio of orders of finite reductive quotients remains.
Transporters for a given \(\kappa\) differ by the connected
centralizer. There is one stable class of embeddings and one
conjugacy class in the chosen finite target by
\cite[Lemma~2.2.2]{KV}. The torus exists there since
\(xwx^{-1}\in W_Y\). In particular a trivial frequency selects
only the identity datum.

As \(Z(\wh G)=1\), all Weil lifts centralize the defining element
itself \cite[(27.9)]{Arthur}. Its centralizer is connected, so the
global datum is split with direct section. Different types at
different primes cannot occur in one datum. Its coefficient follows
from \cite[\S5.1]{MWVI}. The fixed dual center of \(Y\) has order
three and its locally trivial cohomology kernel vanishes by
Chebotarev. The normalizer fixing the defining element acts by inner
automorphisms. In particular conjugacy with its inverse contributes
no extra factor.

For the second projection write \(Q_Y\subset L\subset P_Y\) for
the coroot, actual and adjoint cocharacter lattices, in transported
coordinates. Put \(w'=xwx^{-1}\). Since
\((1-w')P_Y\subset Q_Y\) and
\([P_Y:Q_Y]=|\det(1-w')|=9\), equality holds. Thus the three changes
in \(Q_Y/(1-w')L\) are effected by adjoint torus translation.
Their annihilator in the fixed dual torus is exactly \(Z(\wh Y)\).
The three hyperspecial tests have identical stable orbital integrals,
by identity transfer. In the average any further noncentral
compatible element pairs nontrivially with the changes and disappears.
For this last use of \cite{KV}, the central cocycle of a trivial
twist is trivializable, since it is locally trivial with finite
constant coefficients. The cancellation is on each character-weighted
orbital sum. It persists with auxiliary data, which change the common
scalar on a matching class \cite[\S\S1.2.9, 1.3.2]{KV}. This needs
no connectedness of the further centralizers. Only the identity term
of the second stabilization remains, and the hyperspecial cuspidal
type kills every proper induction by \lrf{types}.
\end{proof}

\subsection{Counting at 37}\label{count}

Let \(C_\lambda=|\operatorname{Stab}_{W_G}(\xi_\lambda)|\).
For \(\lambda_0\) the stabilizer has order \(432\). In the model
of \sect{roots} the exponent vector \((-36,1,\ldots,8)\) modulo
nine gives trivial-root system \(A_2^3+A_1\), so the order is
\(6^3\cdot2\). This number is a local weight, not a count of global
representations.

For a tuple of common proper type \(Y\) let
\(T_{Y,\lambda}(\boldsymbol\kappa)\) be the cuspidal trace with the
averaged types of \lrf{projection}. At ordinary places require the
prescribed \(G\)-images, at infinity use the spherical line at zero,
and at \(37\) extract the constant coefficient of the chamber sum
of \lrf{jacquet} for \(\xi_\lambda\). Then
\begin{equation}\label{positive}
   \wh m_\lambda(\boldsymbol\kappa)
    =\frac{T_{Y,\lambda}(\boldsymbol\kappa)}{3C_\lambda}
    \ \ge\ 0 .
\end{equation}
Indeed \lrf{types} identifies the source cuspidal counts. Its
\(37\)-weight is \(C_\lambda\) by the geometric lemma, and
\lrf{projection} gives the factor \(1/3\).
All surviving local weights on \(Y\) are nonnegative by
\eqref{jac}. In particular this is a signed Fourier identity
with the positive sign fixed by \sect{measures}.

For later use consider one irreducible constituent at \(37\) on
\(Y\), with a contributing exponent \(\mu\), stabilizer of order
\(e_0\) in \(W_Y\), and Jacquet multiplicity \(m'\).
Its multiplicity is constant on the \(W_Y\)-orbit. Indeed, by
transitivity pass to the rank-one Levi of a simple reflection.
In a constituent containing such a weight the character occurs
as a quotient of its torus Jacquet module, by taking the generalized
eigenspace. Reciprocity embeds that constituent in the unitary
rank-one induction. When the reflection moves the weight this
induction is irreducible, with both exponents once. If it fixes the
weight there is nothing to compare. Now use Jacquet exactness
and simple reflections. This also shows why reducibility in the
smaller group causes no loss.

There are \(C_\lambda/e_0\) matching chambers, by counting
transporters modulo \(W_Y\). The weight of this constituent in
\(T_{Y,\lambda}/C_\lambda\) is consequently
\begin{equation}\label{fraction}
                              m'/e_0 .
\end{equation}
Equivalently sum over the entire compact character orbit and divide
by \(|W_Y|\). The latter prescription is the one that appears after
cyclic transfer.

\section{Excluding proper inducing groups}\label{levi}

Over \(K\) the given parameter is a torus character. To exploit this
fact without assuming a global correspondence we need a way to
recognize torus contributions from almost all their local classes.
We begin with a restriction on possible cuspidal supports.

\begin{proposition}\label{obstruct}
Let \(M\) be a proper Levi of split \(E_8\) with nonempty root
system over a totally real field \(D'\), and \(F'/D'\) cyclic of
any degree \(b\). There is no unitary cuspidal representation of
\(M\), spherical tempered at infinity, whose Satake classes are
compact almost everywhere and equal to the identity at almost
every completely split prime of \(F'/D'\).
The same exclusions hold if the conditions are imposed after
inclusion into the dual \(E_8\).
\end{proposition}

\begin{proof}
The inclusion uses the same torus, and Weyl conjugacy preserves
compactness and the identity. All Euler products in the proof omit
a fixed finite set containing the ramified and exceptional places.
The following elementary estimate will be used twice:
\begin{equation}\label{split}
 b\sum_{v\ {\rm split}} q_v^{-z}=
       \log\frac{1}{z-1}+O(1),\qquad z\downarrow1 .
\end{equation}
Expand the logarithm of \(\zeta_{F'}(z)\). Outside the split primes
all residue degrees are at least two, and the higher powers are
summable.

\smallskip
\noindent\emph{A linear factor.}
If a component has type \(A_{a-1}\), \(a\ge2\), restrict through
the product of the simply connected factors with the connected
center, and take the \(\SL_a\) factor. Then lift along
\(\SL_a\hookrightarrow\GL_a\). The two directions are respectively
Theorems 5.2.1 and 5.2.2 of Labesse--Schwermer \cite{LS}.
Injectivity in the second direction is important. We need a
cuspidal constituent only. Choose the linear cusp \(\pi\) unitary.
At good places restriction of unramified induction identifies its
projective class. Compact eigenvalue ratios and the unitary central
character give compact eigenvalues, scalar at split places.

For each of the \(b\) characters \(\eta\) through the cyclic group
take the incomplete Rankin--Selberg product of \(\pi\) with
\(\pi^\vee\otimes\eta\). Sum the logarithms of the absolute values.
For the first powers of primes, orthogonality leaves just the split
places, with coefficient \(b a^2\). Compactness bounds the remaining
sum. Hence by \eqref{split} the coefficient of \(\log(1/(z-1))\)
is \(a^2\). Each product has at most a simple pole, possible only
for a self-twist \cite[Proposition~3.6]{JS}, \cite{JPS}. Comparing
central characters gives \(\eta^a=1\). There are at most
\(\gcd(a,b)\) such twists, a contradiction.

\smallskip
\noindent\emph{Adding one root.}
The remaining groups have no linear factor to use in this argument.
Instead we add a node and use the scalar of an intertwining operator
in the larger group. The pole bound now comes from positivity of a
truncated inner product.

Write \(I\) for the nodes of \(M\). Adjoin an adjacent node \(i\)
to obtain a Levi \(L'\) in which \(M\) is maximal. For each positive
radical root \(\beta\) put \(j_\beta=\langle\omega_i,\beta^\vee\rangle\),
where \(\omega_i\) is the ambient fundamental weight. Write \(d\)
for the number of roots of grade \(j_\beta=1\). In the span of
the simple coroots of \(L'\), let \(y\) be the primitive integral
cocharacter perpendicular to \(I\), with \(r=\langle\omega_i,y\rangle>0\).
The weight \(\omega_i\) is an algebraic character of \(M\) since
the \(E_8\) lattice is unimodular.

Twist the given cusp by \(\eta\circ\omega_i\) and induce with
complex parameter \(z\omega_i\), projecting away the split center
of \(L'\) in the complex direction. This does not change the
grades. For dual torus representatives \(t_v\), the unramified
scalar of the standard intertwiner outside the omitted places is
\cite[Ch.~5]{Euler}
\[
 C_\eta(z)=\prod_{v,\beta}
 \frac{1-\beta^\vee(t_v)\eta_v(\varpi_v)^{j_\beta}q_v^{-1-j_\beta z}}
      {1-\beta^\vee(t_v)\eta_v(\varpi_v)^{j_\beta}q_v^{-j_\beta z}} .
\]
The coroot is a character of the dual torus. The product converges
absolutely for \(\Re z>1\). Only the first powers at grade one can
contribute an unbounded logarithm. Orthogonality and \eqref{split}
give
\begin{equation}\label{divergence}
             \sum_\eta\log|C_\eta(z)|=d\log\frac1{z-1}+O(1).
\end{equation}

We justify the upper bound on this divergence. Apply the exact
rank-one truncated inner product formula \cite[Proposition~15.3,
(15.11)]{Arthur} to a fixed flat section \(f\) at \(z=1+it\)
with \(t\to0\), keeping a sufficiently regular truncation fixed.
For the global operator \(A(z)\) the identity square has denominator
proportional to \(2\Re z\), the reflected square to \(-2\Re z\).
The latter is a negative coefficient bounded away from zero times
\(\|A(z)f\|^2\). Mixed terms have denominators proportional to
\(\pm2it\). They vanish unless the parabolic is self-associate
and the returning reflection preserves the twisted cusp on the
norm-one Levi. Thus positivity gives
\[
  c_f\|A(z)f\|^2\le C_f+
        C'_f |t|^{-1}\|A(z)f\|,\qquad c_f>0,
\]
with \(C'_f=0\) in the absence of a mixed term. By meromorphy there
is at most a simple pole, and none without a mixed term.

This bound passes to the partial scalar. At each omitted finite
place use a section supported on a compact open part of the open
Bruhat cell. In coordinates \(\dot v^{-1}u\) take a fixed nonzero
vector times the indicator of a small compact open subgroup in
the integration variable. The opposite evaluation of the integral
is then nonzero and holomorphic at one. The section can be flat by
taking integral representatives and small support. At infinity the
spherical tempered gamma ratios are nonzero and finite there.
Factorization in the convergence region and continuation now extract
\(C_\eta\) without a cancelling local zero. Conjugation on the
cuspidal space is invertible, including in the presence of multiplicity.

If two twists admit a mixed term, their central character ratio
on \(y\) must be invariant under inversion, the action of the
reflection. Thus \((\eta/\eta')^{2r}=1\) on norm-one id\`eles and
hence everywhere, since the norm quotient is connected and the
characters are finite. At most \(\gcd(2r,b)\) factors in
\eqref{divergence} have a pole. Zeros can only reduce the divergence.
We conclude \(d\le 2r\).

There is only one branching node. After excluding all \(A\) factors
the remaining diagram is connected and contains the branch and
its three neighbors. Number the chain \(1,3,4,5,6,7,8\) with \(2\)
attached to \(4\). The seven proper possibilities, with intervals
in numerical order, are
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\(I\)&\(2\)--\(5\)&\(2\)--\(6\)&\(2\)--\(7\)&\(2\)--\(8\)&\(1\)--\(5\)&\(1\)--\(6\)&\(1\)--\(7\)\\
Node added&1&1&1&1&6&7&8\\
\(r\)&2&4&2&4&4&3&2\\
\(d\)&8&16&32&64&16&27&56\\
\bottomrule
\end{tabular}
\end{center}
For each column one obtains \(y\) by taking the \(i\)-th column
of the inverse Cartan matrix on the enlarged diagram and clearing
denominators primitively. Count the positive roots with coefficient
one at \(i\). The file \texttt{verify.py} does both calculations.
In all seven cases \(d>2r\).
\end{proof}

The need to adjoin a node explains the limitation of the argument.
It excludes all non-toral proper Levis. There is no larger finite
irreducible diagram in which to apply it to \(E_8\) itself.

\section{Cyclic transfer at the marked primes}\label{cyclic}

In \eqref{positive} all the quantities to be bounded are cuspidal
traces on \(H\) or \(J\). To compare such traces over \(K\) we will
enlarge the center first. This allows one calculation to serve both
groups. The marked tests have two jobs. They remove every proper
twisted datum and then distinguish the torus characters in the
remaining trace. We treat these jobs separately.

\subsection{The central extension}\label{enlarge}

For \(Y=H,J\) identify the kernel of \(Y_{\rm sc}\to Y\) with
\(\mu_3\). Put
\[
 X=X_Y=(Y_{\rm sc}\times\Gm)/\{(a',a'^{-1}):a'\in\mu_3\},
 \qquad p_X:X\to Y,\qquad D_X([g,z])=z^3 .
\]
The kernel \(Z_1\) of \(p_X\) is a split torus of dimension one.
The derived group is simply connected and \(D_X\) restricts to
cubing on \(Z_1\). For \(H\) one may use the concrete model
\(\{(g,t')\in\GL_9\times\Gm:\det g=(t')^3\}\), via
\([g_0,z]\mapsto(zg_0,z^3)\). Dually \(\wh X\) has connected
center, derived group \(\wh Y\) and quotient \(\wh Z_1\).

Take \(R_X=\Res_{K/\Q} X_K\) with the cyclic shift. We also use
\(R_G\) defined in the same way. A twisted dual element is a tuple
followed by the shift. Conjugating successively puts the product
\(s_0\) of its components in the first position and ones elsewhere.
The centralizer identifies by first projection with
\(C_{\wh X}(s_0)\). For the full norm datum \(s_0\) is central.
In \(\wh Y\) a central element need not have a central ninth root.
In \(\wh X\) it always does. Thus we can take a constant central tuple
and remove it by the invariant center. The centralizer is diagonal
with the direct Weil section, and its normalizer preserving the
datum acts by inner automorphisms. Here a locally trivial central
cocycle is trivializable by Shapiro and the character theorem for a
split torus. This gives a unique full norm datum. For \(G\) the
dual center is already trivial.

\begin{lemma}\label{scalar}
The coefficients of the full norm data for \(X\) and \(G\) are
\(1/9\) and one, respectively.
\end{lemma}
\begin{proof}
Use the first formula of \cite[\S5.1, p.~88]{MWVI}.
For \(X\) both fixed dual centers are connected. The locally trivial
kernels vanish by Shapiro and Hilbert 90. The shift fixes the rational
split center and the intersection of the connected invariant center
with the connected fixed torus is connected. The remaining denominator is
\[
      \left|\pi_0\left(
       ((\C^\times)^9/\Delta\C^\times)^{C_9}
                        \right)\right|=9 .
\]
Indeed the ratio of consecutive coordinates is a common ninth root
of unity. This quotient is taken \emph{before} fixed points.
We work modulo the positive real split center as in
\sect{stabilization}. Its character is fixed at zero and norm
transfer is already in the real convolution. There is no further
index for this line. For a split one-dimensional torus the same
factor converts the nine characters through \(K/\Q\) below to the
single trivial character above. For \(G\) the central quotient is
trivial as well.
\end{proof}

Lift the three test measures of \lrf{projection} to \(X\) by
pulling back their finite characters and using hyperspecial probability
at each translate. Reduction is surjective with split torus kernel,
by the root groups and Hilbert 90. The three changes are exactly
the rational changes on \(X\). Indeed, for \(w'=xwx^{-1}\),
\[
 \wh T_X^{w'}=\wh T_Y^{w'} Z(\wh X),\qquad
 \pi_0(\wh T_X^{w'})=\wh T_Y^{w'}/Z(\wh Y).
\]
The first equality follows since the central torus maps onto
\(\wh Z_1\) by the cube. The second group has order three and its
dual is the subgroup of changes of \sect{two}. Equivalently,
\(H^1(T_{X,w'})\) injects into \(H^1(T_{Y,w'})\) by the split
kernel, and these are precisely the adjoint translates already
constructed. The common finite inertia character is included by
\(\wh Y\hookrightarrow\wh X\).

\subsection{An orbital comparison before taking stable classes}\label{flags}

Let \(A\) be the local field at a mark, \(B'/A\) unramified of
degree nine, and \(\varphi\) arithmetic Frobenius on \(\breve A\),
the completed maximal unramified extension. Its restriction to
\(B'\) is the chosen generator at \emph{every} mark. In this
subsection \(L'\) denotes \(X\) or \(G\). On a vertex quotient
take the finite Shintani pullback of a class function, then inflate
against the upper parahoric probability. On finite points this means
evaluating the lower function at \(\varphi^9(y)y^{-1}\) for input
\(y^{-1}\varphi(y)\). Lang's theorem gives the bijection of classes
and identifies the centralizers \cite[\S8]{DM}.

\begin{lemma}\label{localmatch}
The average of these upper tests over the three changes on \(X\),
or all nine changes on \(G\), transfers to the lower average for
the full norm datum. All its proper twisted transfers vanish.
The stable trace of the lower average is its ordinary cuspidal trace.
\end{lemma}

\begin{proof}
First we compare individual orbital integrals. For a bounded regular
semisimple element \(\gamma\) over \(A\) solve
\[
       \varphi^9(x')=\gamma x',\qquad
       \delta=(x')^{-1}\varphi(x')\in L'(B').
\]
This is Lang lifting at a fixed vertex. For \(X\) boundedness gives
valuation zero under \(D_X\), hence trivial component in the extended
affine Weyl group modulo the affine group, since the derived group
is simply connected. For \(G\) there is no component. The action
preserves types, so a bounded subgroup considered here fixes a
vertex in the semisimple building. Conversely a contributing twisted
element can be conjugated into a parahoric and the reverse Lang
equation solved there. The choices differ by right \(L'(B')\) or
left \(L'(A)\), respectively. This gives the same class correspondence
for every vertex.

Let \(P\) denote the vertex parahoric over \(\breve A\). On
\(L'(\breve A)/P\), multiplication by \(x'\) identifies
\[
 \{C:\varphi^9 C=C,\ \delta\varphi C=C\}
       \longleftrightarrow
 \{D':\varphi D'=D',\ \gamma D'=D'\}.
\]
Indeed both equations follow by substitution. Take rational coset
representatives \(h,g\) by Lang lifting. Then \(z=g^{-1}x'h\in P\)
satisfies
\[
 z^{-1}\varphi z=h^{-1}\delta\varphi(h),\qquad
 \varphi^9(z)z^{-1}=g^{-1}\gamma g .
\]
The two test values agree on reduction. The bijection intertwines
centralizer actions, so summing over centralizer orbits with inverse
stabilizer volumes gives equality of the raw orbital integrals.
This proves full norm matching by \sect{measures}.

For proper data we need the weights of rational classes within a
stable class. We give the cocycle check because a stable equality
would lose precisely this information. In its centralizing torus
write \(\gamma=\gamma_0\gamma_+\) with finite prime-to-\(p\) and
pro-\(p\) parts. Put \(a_+=\gamma_+^{1/9}\) in the latter group.
Solve \(\varphi^9 x=\gamma_0 x\) as before. This time \(x\) belongs
to a finite unramified extension, since \(\gamma_0\) has finite
order. We may represent the twisted class by \(x^{-1}a_+\varphi x\).
Indeed solve \(\varphi(y)=a_+y\) in the connected torus parahoric
and take \(x'=yx\). The pro-\(p\) part lies there since torsion in
the inertia coinvariants is killed by the inertia image order,
which divides the Weyl order and is prime to \(p\).
Equivalently, solve by successive additive Lang equations on the
congruence subgroup over a splitting field, take the inertia norm
and then the unique root of that prime-to-\(p\) degree.

For \(\gamma'=g\gamma g^{-1}\) stably conjugate, use the
corresponding solution \(x_1\). In the nine factors over an algebraic
closure a conjugator is
\[
             z_i=(\varphi^i x_1)^{-1}g\varphi^i x,\qquad 0\le i<9 .
\]
At the wrap the relation \(g\gamma_0g^{-1}=\gamma'_0\) gives the
same formula. The centralizer identification sends \(t'\) to
\(((\varphi^i x)^{-1}t'\varphi^i x)_i\). For a Galois element
\(\eta\), its permutation of factors cancels the shift of the
powers of Frobenius up to the wrap, which is central on this torus.
Consequently \(z^{-1}\eta(z)\) corresponds to \(g^{-1}\eta(g)\).
Every class in a bounded stable class is bounded. The relative
transfer character on these classes is therefore given by the
product \(s_0\) of the dual components, by restriction to the
diagonal torus \cite[Appendix A.1]{KottAppendix}, \cite[\S5.6]{KS}.

To apply ordinary transfer one must allow disconnected centralizers
in \(\wh X\). In the representative \((s_0,1,\ldots,1)\rtimes\tau\),
divide a Weil lift by the corresponding power of this twisted
element to remove its permutation part. Its first coordinate then
lies in \(C_{\wh X}(s_0)\). The ambiguity is a power of \(s_0\)
in the identity component. Since the twisted element acts trivially
on its centralizer, the component actions compose. They give the
ordinary endoscopic extension by \(C_{\wh X}(s_0)^\circ\) and
the same relative character. The identical description holds for
\(\wh G\). The remaining factor is common on the stable class.

Now apply \cite[Theorem~2.2.5]{KV} to this ordinary weighted sum.
Ramified data give zero. A proper unramified match transports a
noncentral \(s_0\) to a fixed torus element. The connected fixed
part is central, so it pairs nontrivially with the changes. Their
average gives zero. Applying the same argument to ordinary
stabilization downstairs leaves the identity datum, and the mark
kills proper induction. This proves the last assertion.
\end{proof}

\subsection{Which finite principal series survives?}\label{finite}

The orbital argument tells us what the twisted test transfers to.
We now compute its trace upstairs. We need an odd power of Frobenius.
The split power displayed in Digne--Michel \cite[\S10.6, p.~154]{DM}
is \(F_0^{2m}\). We give the fixed-point calculation for the
power nine to specify both the character and the sign.

Let \(L'\) now denote a split finite reductive quotient used at a
mark, with Frobenius \(\varphi\), upper Frobenius \(\varphi'=\varphi^9\)
and upper field size \(Q=q^9\). Write \(w'\) for the Weyl element
of its marked torus, \(P=w'\varphi\) on the split torus \(T\),
and \(\theta\) for the character of \(T^P\).
Set
\[
   N_P(\tau)=\prod_{i=0}^8P^i(\tau),\qquad
   \beta=\theta\circ N_P\quad\text{on } T^{\varphi'} .
\]
The norm maps onto \(T^P\). Given \(a'\in T^P\), solve
\(c/\varphi'(c)=a'\) by Lang. Then \(c/P(c)\) is
\(\varphi'\)-fixed and has norm \(a'\). Also
\(\ker N_P=(1-P)T^{\varphi'}\), by counting. This proves the
factorization used in \sect{markings}. Throughout \(\beta\) has
order prime to six, is Weyl regular and is nontrivial on all
coroots. The last two assertions hold even in the ambient root
system by \sect{roots}.

Use left translation in the finite principal series \(I_f(\beta)\),
with right transformation \(f(xtu)=\beta(t)^{-1}f(x)\) for
\(u\in U\), the positive unipotent group. Define
\[
  \Sigma f(x)=f(\varphi^{-1}x),\quad
  (M_{w'}f)(xU)=\sum_{zU:\ x^{-1}z\in U\dot w' U} f(zU),\quad
  A_f=Q^{-\ell(w')/2}M_{w'}\Sigma .
\]
The sum is on upper rational points. Length is in this quotient.

\begin{lemma}\label{finitelemma}
The operator \(A_f\) implements \(\varphi\) unitarily, \(A_f^9=1\),
and for \(\delta=y^{-1}\varphi(y)\) fixed by \(\varphi'\) and
\(\gamma=\varphi'(y)y^{-1}\) one has
\[
       \tr(I_f(\beta)(\delta)A_f)=R_{T_{w'}}^\theta(\gamma).
\]
\end{lemma}
\begin{proof}
In a reduced product of simple sums the open root-cell coordinates
are unique, giving the braid relations. In the square of a simple
sum the \(Q\) diagonal terms have torus sign \(\alpha^\vee(-1)\),
trivial on this character. The other terms cancel by summing the
nontrivial coroot character over the multiplicative group.
Thus the normalized simple maps have square one on the direct
sum of the Weyl translates, and their inverses are their adjoints.
Field pullback commutes with the sums. As \(\beta\circ P=\beta\)
and \((w')^9=1\), the operator returns to the chosen summand
and has ninth power one.

A diagonal contribution on the flag \(xB\) requires
\(x^{-1}\delta\varphi(x)\in U\tau\dot w'U\). The contributing coset
is \(\varphi(x)(w')^{-1}(\tau^{-1})U\). The inverse field pullback
and right covariance give weight \(\beta(\tau)\).
Passing from \(xB\) to \(xU\) gives, before the factor
\(Q^{-\ell(w')/2}\),
\begin{equation}\label{countflags}
 \frac{1}{|T^{\varphi'}|}\sum_{\tau\in T^{\varphi'}}
 \theta(N_P\tau)\,
 \#\{xU\in(L'/U)^{\varphi'}:
              x^{-1}\delta\varphi(x)\in U\tau\dot w' U\}.
\end{equation}
Solve \(c/P(c)=\tau\). The map \(xU\mapsto gU=yxcU\)
identifies this set with
\[
 \{gU:g^{-1}\varphi(g)\in U\dot w'U,\quad
                 \varphi'(gU)=\gamma g(N_P\tau)^{-1}U\}.
\]
Indeed \(c/\varphi'(c)=N_P\tau\) gives the second equation and
the first follows by moving \(c\) past the Weyl representative.
Both computations reverse.

These are fixed points on the Deligne--Lusztig cover for the
composition of \(\varphi'\) with left \(\gamma^{-1}\) and right
\(N_P\tau\). Apply the Frobenius trace formula. Since the norm has
equal fibers, \eqref{countflags} projects to the right pullback
eigenspace of character \(\theta^{-1}\) with left action by inverse
pullback. This is the convention giving \(I_f(\theta)\) for
\(w'=1\). By \cite[Theorem~9.7 and Corollary~9.9]{DL}, using
\(q>30\) and nonsingularity, its compactly supported cohomology is
concentrated in degree \(\ell(w')\). This is even since \(w'\) has
odd order. General position gives one irreducible, so \(\varphi'\),
which commutes with both actions, contributes a scalar. Thus the
claimed trace identity holds up to a constant \(c_0\). It has
modulus one by finite character orthogonality and the isometry
of the class correspondence.

At \(\delta=1\) the trace belongs to \(\Q(\mu_n)\) by the matrix
formula, and to \(\Q(\mu_9)\) by the power identity. Hence it is
rational and \(c_0=\pm1\). For a rational regular unipotent \(u\)
the norm is geometrically conjugate to \(u^9\), still regular since
\(p\nmid9\). Its Deligne--Lusztig value is one
\cite[Theorem~9.16]{DL}. The operator \(I_f(\beta)(u)A_f\) has
finite order and its ninth power is \(I_f(\beta)(u^9)\).
Reducing the eigenvalue sum modulo a prime above three gives
\(c_0^9\equiv\tr I_f(\beta)(u^9)=1\), the last equality by the
unique fixed flag and trivial diagonal. This fixes the sign.
\end{proof}

For the conjugate test, twisted character orthogonality now selects
just this finite principal series. On its isotypic space the
integral of the conjugate twisted character acts on the finite
factor by \(A_f^{-1}/\dim I_f(\beta)\). Taking the twisted trace
therefore reads the trace on the multiplicity space relative to
\(A_f\). At a hyperspecial vertex the pro-unipotent invariants in
a local principal series are exactly the corresponding finite
induction by Iwasawa decomposition. An adjoint torus translate
preserves its angular character, though it can change the scalar
of the intertwiner. In particular a compatible irreducible finite
type contributes at most one in modulus to a unitary twisted trace.

\section{Determining all differences of multiplicities}\label{bound}

\subsection{A lower bound from three lifts}

Fix a nontrivial tuple of common type \(Y\). On \(X=X_Y\) use the
lifted mean at each mark, with the inertia transported according
to that entry of the tuple. Compare over \(K/\Q\) by \eqref{stab}.
At the marks use the Shintani pullbacks. At \(37\) use the upper
test of \lrf{ramlemma} with trivial angular character and take the
constant coefficient divided by \(|W_Y|\). This uses all nine
lattice directions, eight root directions and one central direction.
At the real places take spherical type and parameter zero.

At ordinary places keep all upper systems with classes in
\(\wh Y\subset\wh X\) whose images in \(\wh G\) are the restrictions
of \(R\). In other words the image at a place over \(p\) must be
\([R(\Frob_p)^{f_p}]\). Let \(D_X^{\rm tr}\) be the resulting
\emph{lower} ordinary trace, with every preimage and the full
norm condition at \(37\), before multiplication by \(\iota\).
By Lemmas \ref{scalar} and \ref{localmatch} the twisted discrete
trace upstairs equals \(D_X^{\rm tr}/9\). The latter is nonnegative
because the lower tests count cuspidal types and Jacquet
multiplicities.

We claim
\begin{equation}\label{lower}
     \sum_\lambda\wh m_\lambda(\boldsymbol\kappa)
       =\sum_\lambda\frac{T_{Y,\lambda}(\boldsymbol\kappa)}{3C_\lambda}
       \ \le\ \frac{D_X^{\rm tr}}9 .
\end{equation}
Pull back cusps from \(Y\) to \(X\). The map is onto on rational and
adelic points by Hilbert 90, and the kernel quotient is compact
modulo the positive real center. The unipotent constant terms agree.
Thus every copy injects. At \(37\) the unipotent radicals agree,
and the full sum over the norm-trivial angular characters counts
its exponent orbit with weight
\((|W_Y|/e_0)m'/|W_Y|=m'/e_0\), just \eqref{fraction}.
Distinct lower \(G\)-systems used here are disjoint by their good
images or their \(37\)-orbits.

Now take a primitive Hecke character \(\eta\) through \(K/\Q\).
Twist each pullback by \(\eta^j\circ D_X\) for \(j=0,1,2\).
Their restrictions \(\eta^{3j}\) to \(Z_1\) are distinct. The
twists are unramified at the marks, preserve the complete sum at
\(37\) with its norm uniformizer, and disappear after powering at
the ordinary places. Their real characters are trivial. We have
therefore found three disjoint lifts with identical weights, proving
\eqref{lower}. The three lifts
compensate for the change from \(1/3\) in
\eqref{positive} to \(1/9\) in the cyclic comparison.

\subsection{An upper bound from a single orbit}\label{orbit}

We compute the same expression from above. First the central
character on \(Z_1\) of any inducing datum is trivial at almost
all places since the prescribed dual classes lie in \(\wh Y\).
Hence it is trivial globally by weak approximation. Cusps in the
inducing Levi descend modulo \(Z_1\), again by Hilbert 90. Their
classes are compact almost everywhere and equal to one at primes
split in \(F/K\), by the dual inclusion into \(\wh G\).

For \(H\), every nonempty root support has a linear factor, and
the Rankin--Selberg argument in \prf{obstruct} applies even to
the whole group. For \(J\), if any root of the \(A_2\) factor is
present the same argument applies with rank two or three on the
linear group. Otherwise the Levi is a Levi of \(G\). Indeed the
centralizer of the connected \(A_2\) torus in \(G\) has just the
\(E_6\) roots described in \sect{roots} and the full torus.
Apply \prf{obstruct} in this case. Thus only toral terms of
\eqref{weyl} can remain.

Any such Hecke character of the split torus has \(n\)-th power
trivial at almost all places, hence everywhere. It factors through
\(N\), since it is trivial at almost all split primes of \(F/K\)
and we can apply Chebotarev to the compositum of the finite
abelian extensions in question. Its value on \(u\) must be
\(x(t)\) for some \(x\in W_G\), by considering primes of Frobenius
\(u\). The \(W_Y\)-orbit is invariant under the field action if
and only if
\[
                  xwx^{-1}\in W_Y ,
\]
since \(t\) has trivial stabilizer. Equivalently,
\(x^{-1}\epsilon_Y\in\wh T^w\). Thus returning orbits correspond
bijectively to the six or two characters of the indicated type.
Each orbit has \(|W_Y|\) members, with a unique returning Weyl
element per member. On the quotient by the central direction this
element acts as a conjugate of \(w\) or its inverse, so its
determinant factor in \eqref{weyl} is \(1/9\).

For clarity, all the finite local toral inductions in this calculation
are irreducible. The cyclic image has order prime to three. Lift
a generator through the simply connected covering of \(\wh Y\)
with unchanged order. This lift is unique among lifts of that
order, since the kernel has order three. The connected centralizer
upstairs therefore maps onto the full centralizer. Adding the
connected center of \(\wh X\) preserves connectedness. Apply the
unitary criterion as in \sect{ordinary}. At the real places only
the spherical line is used.

At a mark with entry \(\kappa_i\), \lrf{finitelemma} selects the
finite principal series whose angular orbit is obtained by
transporting the defining inertia by \(x_i\) with
\(x_i^{-1}\epsilon_Y=\kappa_i\). The character on units sees
the generator \(u\) because inertia is full. If the orbit
represented by \(x\) contributes there, then \(x(t)\) and
\(x_i(t)\) are \(W_Y\)-conjugate. Regularity in \(G\) forces
\(W_Yx=W_Yx_i\). This applies to each hyperspecial translate
because adjoint torus translation transports the Borel and fixes
the split torus. Consequently
\[
                 x^{-1}\epsilon_Y=\kappa_i\quad\text{for every }i .
\]
This is where the common orientation at the marks is used.
It leaves one possible orbit when all the frequencies agree,
and none otherwise.

The global standard intertwiner is unitary at the unitary point
\cite[Theorem~7.2]{Arthur}. Relative to local unitary
intertwiners it contributes a scalar of modulus one on the
spherical real part. Each marked trace has modulus at most one
by the end of \sect{finite}. At \(37\) the torus character is
trivial and the divided Iwahori trace has modulus one. All
remaining tests use spherical lines. The reciprocal Weyl order
in \eqref{weyl} cancels the number of orbit members. Therefore
\[
       0\le D_X^{\rm tr}/9
       \le \tfrac19\one_{\{\kappa_1=\cdots=\kappa_k\}} .
\]
Together with \eqref{lower} and \lrf{projection} this proves
\eqref{goal}.

\subsection{One nonzero linear contribution}\label{witness}

For \(\lambda_0\) we show
\(\wh m_{\lambda_0}(a,\ldots,a)>0\).
By \eqref{positive} we need a single cusp on \(H\) with a nonzero
local contribution at every place. In the three-term mean at each
mark it suffices to use the reference term.

Let \(\chi\) be the Hecke character of \(K\) through \(N\)
sending \(u\) to \(\zeta_n\). By cyclic automorphic induction
\cite{AC}, \cite[Theorems~1--5]{Hen},
\(\Pi=\operatorname{AI}_{K/\Q}\chi\) is a cusp on \(\GL_9\) because the orbit
has size nine. Its determinant is trivial by \eqref{tw} and the
even permutation. It thus gives a cusp on \(P=\PGL_9\).
At ordinary primes the projected Satake classes have the required
images, and infinity is split with trivial characters.
At \(37\) the full list of angular characters is the permutation
spectrum of the cyclic group, with trivial value on the norm
uniformizer. The Jacquet module has an exponent mapping to the
required one on the common torus. We can choose its order in
the orbit, since all Weyl translates occur.

At a mark the inducing extension is unramified and the character
has regular residue orbit. The level-zero correspondence
\cite[Theorem~2]{BH}, \cite[Proposition~4.3]{Yang} gives the finite
cuspidal type with this orbit, since its correction is unramified.
For the compatibility with the reference type, both cubes and
ninth powers are automorphisms on units since \(p\equiv2\bmod3\).
Thus \(\GL_9(\Z_p)=\Z_p^\times\SL_9(\Z_p)\) and the central
coverings induce isomorphisms on the finite special and projective
groups in question. Under such a covering a lift in the
Deligne--Lusztig variety satisfies the defining Lang condition up
to a central element. There is a unique correction in the kernel,
since \(z\mapsto z^{-1}\varphi(z)\) is bijective there. This
identifies the finite types, with scalar units acting trivially.
In Green's parametrization the label is the same Frobenius orbit.
Indeed on regular elliptic elements both descriptions give its
orbit sum \cite[Theorem~4.2]{DL}. Two distinct regular orbits
would give a difference of squared norm \(18(p^9-1)\) for counting
measure on \(\F_{p^9}^{\times}\). The exceptional subfield
\(\F_{p^3}\) could account for at most \(324(p^3-1)\).
See also \cite[\S7.2]{E6}.

There is a global issue with restricting the chosen vectors to
\(H\). The image of \(H(\A_\Q)\) in \(P(\A_\Q)\) consists of
projective matrices with locally cubic determinant. Take level
\(V\) on \(P\) given by the reference pro-unipotent kernels at
the marks, the pro-unipotent Iwahori at \(37\), ordinary hyperspecials
and the real maximal compact. Determinant divides the quotient
into three parts, indexed by
\[
 \A_\Q^\times/(\Q^\times\A_\Q^{\times3}\det V)
       \simeq \Z_{37}^\times/(\Z_{37}^\times)^3 .
\]
Indeed clear valuations rationally. All ordinary unit determinants
are available and the marked units are cubes. The principal units
at \(37\) are cubes as well. A remaining rational multiplier has
all valuations divisible by three and is itself a cube.

Choose a nonzero vector in the indicated type spaces and the
generalized exponent space at \(37\), using \lrf{jacquet}.
It has a nonzero value on one part of this quotient. Right
translation by a suitable diagonal unit at \(37\) moves this to
the identity part. Such translations normalize the level and
commute with the compact torus projections and the translations
\eqref{translation}. Restrict the resulting function to \(H\).
It is nonzero since each point of the identity part has a representative
in the image. Cuspidality persists because the unipotent radicals
identify.

For the local conditions under restriction, at ordinary primes
restriction of the spherical induction gives the restriction of
its torus parameter. Concretely the extra compact cosets have
diagonal unit representatives commuting with the Cartan element.
Thus each right coset in a Cartan double coset from \(H\) has
a representative in the image and the normalized coset actions
agree. At \(37\) the pro-unipotent subgroups identify up to the
central kernel, and the normalized translations for cocharacters
of \(H\) act by the corresponding translations before restriction.
This preserves the required exponent on a nonzero image. Projecting
onto the cuspidal summands now gives a positive contribution to
\(T_{H,\lambda_0}\). This proves positivity without a multiplicity formula for
restriction.

\subsection{The congruence}\label{congruence}

By \eqref{positive} and \eqref{goal} every individual Fourier
coefficient off the diagonal vanishes. The annihilator of the
diagonal is the kernel of the sum map \(D^k\to D\). Thus
\(m_\lambda(\mathbf d)=M_\lambda(\sum_i d_i)\) for an integer-valued
function on \(D\). For \(\kappa\ne1\),
\[
  B_{\lambda,\kappa}:=\sum_{d\in D}M_\lambda(d)\langle d,\kappa\rangle
    =9\wh m_\lambda(\kappa,\ldots,\kappa)\in[0,1]\cap\Z[\zeta_3].
\]
Each of these values is zero or one. Their reductions modulo
\(1-\zeta_3\) all equal the table total in \(\F_3\).
By \sect{witness} one of them for \(\lambda_0\) is one. Hence
all eight are one. This exhausts the bound in \eqref{goal} for
each diagonal, so every other system has all eight coefficients zero.

The point mass at zero has all eight coefficients one. Subtracting
it from \(M_{\lambda_0}\) leaves a constant, necessarily a
nonnegative integer by evaluation away from zero. This proves
\thf{main}. For the next comparison we record the average over
all the systems, including the companions that have the same
powers over \(K\). It is
\begin{equation}\label{mass}
    \sum_\lambda 9^{-k}\sum_{\mathbf d}m_\lambda(\mathbf d)
           =\frac19+s+\sum_{\lambda\ne\lambda_0}s_\lambda ,
    \qquad M_\lambda\equiv s_\lambda\in\Z_{\ge0}
                       \quad(\lambda\ne\lambda_0).
\end{equation}

\section{The possible excess over the degree-nine field}\label{degree9}

We now put an equal weight on every entry. Apply the cyclic
comparison to \(G\) itself over \(K/\Q\), using the average of
the nine Shintani pullbacks at each mark. At \(37\) take the
upper Iwahori translation and the constant coefficient divided by
\(|W_G|\). Elsewhere require the upper classes of the restricted
parameter and the spherical real condition. By Lemmas
\ref{scalar}, \ref{localmatch} and \ref{ramlemma}, the twisted
discrete trace equals the left side of \eqref{mass}. There is no
central extension or factor \(1/9\) in this equality.

To interpret the trace we must show that the local average
upstairs keeps a \emph{single} principal series. The finite
character only determines the restriction of its inducing
character to units. The nine vertices distinguish the possible
values on a uniformizer.

\subsection{The value at a vertex}\label{vertex}

At a mark let \(B'/A\), \(\varphi\) be as in \sect{flags}, with
upper cardinality \(Q\). Keep the uniformizer \(\varpi\) of \(A\)
and write \(\beta\) for the upper angular character of \sect{finite}.
For \(z\in\wh T^w\) extend it to \(\chi_z\) by putting \(z\)
on the uniformizer lattice. Let \(I_z\) be normalized induction.
Write \(\wt f_d\) for the twisted test from the vertex \(v\)
of \sect{markings}.

\begin{lemma}\label{vertexlemma}
Every field-invariant irreducible contributing to a marked test
is an \(I_z\). For a single unitary field operator \(A_z\) on \(I_z\)
of ninth power one, independent of the vertex, one has
\[
                   \tr\big(I_z(\wt f_d) A_z\big)=z(d).
\]
Thus averaging over \(D\) has trace one for the trivial \(z\)
and zero otherwise.
\end{lemma}
\begin{proof}
By \lrf{finitelemma} a contributor has the finite principal-series
type on its \(P_v^+\)-invariants. In particular it has pro-unipotent
Iwahori invariants with weight \(\beta\), using the alcove at \(v\)
given by the positive integral roots. By the Jacquet isomorphism
in \lrf{jacquet} its support contains an extension of \(\beta\).
Field transport on \(\beta\) is \(w\) up to the action convention,
and this Weyl identification is unique by regularity. The field
fixes \(\varpi\), so the unramified part is fixed by \(w\). The
nine possibilities are unitary and the inductions are irreducible
by the trivial stabilizer.

Use functions with
\(f(xtu)=\delta_B(t)^{-1/2}\chi_z(t)^{-1} f(x)\)
and left translation. With \(\bar U\) opposite to \(U\) put
\(U_w=U\cap{}^w\bar U\). Use the field operator
\begin{equation}\label{Afield}
 A_z f(x)=Q^{\ell(w)/2}\int_{U_w(B')}
                   (\Sigma f)(xu\dot w)\,du,\qquad
 \Sigma f(x)=f(\varphi^{-1}x).
\end{equation}
The integral is the continued standard intertwiner. There is no
singularity here. In each rank-one integral of a reduced expression
the tail on sufficiently large shells integrates a nontrivial
character on units against a function constant near the limiting
flag, so vanishes. One can also deform the individual exponents
from the convergence chamber. The power of \(Q\) in \eqref{Afield}
is positive because integral root groups have volume one. In the
finite sum of \sect{finite} each point had counting mass one.

On \(P_v^+\)-invariants the decomposition by
\(P_v\backslash G(B')/B(B')\) gives finite principal series
indexed by \(W_{L_v}\backslash W_G\). Indeed start with the
Iwahori double cosets, indexed by \(W_G\) since the split torus
on the right absorbs translations. The vertex reflections combine
them into the indicated left cosets. On each piece restriction
to \(P_v\) gives induction from the reduced Borel with the
transported character, by root subgroup reduction. Regularity
makes these finite constituents distinct. Only the copy on
\(P_v B\) is selected. On it the operator is a scalar multiple
of \(A_f\) for the quotient.

To compute the scalar take the finite Bruhat vector equal to one
on \(U_v\dot w_v U_v\), with \(U_v\) the positive quotient
unipotent. Extend it with Borel covariance, supported on
\(I_v n_v B\) for the adjacent Iwahori \(I_v\). Evaluate
\eqref{Afield} at one. The support condition on \(u\) is
\(u\in I_v\,{}^wB\), hence \(u\in I_v\cap U_w\) by factorization
of \(I_v\) relative to \({}^wB\) and uniqueness in the open cell.
Its reduction acts on the left by a positive unipotent. Replacing
\(\dot w\) by \(n_v\) gives the right covariance factor
\[
   \delta_B^{1/2}(\varpi^{w^{-1}d})z(w^{-1}d)
       =Q^{-\langle\rho,v-w^{-1}v\rangle}z(d).
\]
All signs of Chevalley representatives are invisible to \(\beta\).
For \(\Phi(w)=\{\alpha>0:w^{-1}\alpha<0\}\), the volume is
\(Q^{-\sum_{\Phi(w)}\lceil-\alpha(v)\rceil}\).
Since \(\rho-w\rho=\sum_{\Phi(w)}\alpha\), the net exponent is
\begin{equation}\label{frac}
        \frac{\ell(w)}2-\sum_{\Phi(w)}\{\alpha(v)\}
                  =\frac{\ell_v(w)}2 ,
\end{equation}
where braces denote fractional part and \(\ell_v\) counts integral
inversions. Indeed \(wv-v\in L\). The sum of fractional parts
over all positive roots is therefore the same for \(v\) and \(wv\).
Cancelling the common positive roots leaves equal sums of
\(\{\alpha(v)\}\) and \(\{-\alpha(v)\}\) on the inversions.
Together these count the nonintegral inversions.

The finite normalized operator on this vector has value
\(Q^{\ell_v(w)/2}\) at one by counting its cell. The ratio is
\(z(d)\), as asserted. At zero the ratio is one. By irreducibility
the ninth power and the product with the adjoint are scalars,
hence both the identity by restriction at zero. Twisted character
orthogonality now gives the trace. Finally the \(z\)'s are exactly
the characters of \(D\).
\end{proof}

The surviving unramified part is the one in \(\chi_T\).
A uniformizer from the base is fixed under the local field action,
so its value in the inertia quotient is fixed by the \(h\)-power
action and hence trivial. The length identity \eqref{frac} is
checked at the nine vertices for all six generating powers in
\texttt{checks/vertices.py}.

\subsection{Separating the cuspidal contribution}\label{recover}

By \prf{obstruct} with \(F/K\), the proper inducing supports of
the upper trace are toral. The argument of \sect{orbit} with the
full Weyl group leaves a single free orbit, that of \(\chi_T\).
Each return has determinant factor \(1/9\). The reciprocal Weyl
factor averages over the orbit. All the selected local traces
have modulus one in their chosen normalizations. Thus the total
toral contribution is \(\epsilon/9\), with
\(|\epsilon|\le1\).

On the cuspidal spectrum a cycle of inequivalent representations
has trace zero. For a returning representation the preceding lemma
at every mark forces the prescribed local components. At \(37\)
the upper constant coefficient selects the full trivial-parameter
induction and the field action fixes its Iwahori flag basis. At all
other finite places the spherical data are fixed. Thus the surviving
cuspidal trace is on precisely \(U_1\). Remove from the field action
the local operators of \lrf{vertexlemma}, the natural action at
\(37\), and the transports preserving the spherical vectors
elsewhere, including the real permutations. Their product has ninth
power one. Denote the remaining operator on \(U_1\) by \(A\).
It satisfies \(A^9=1\). By \eqref{mass},
\begin{equation}\label{trace1}
     \tfrac19+s+\sum_{\lambda\ne\lambda_0}s_\lambda
        =\tr(A\mid U_1)+\tfrac{\epsilon}9 .
\end{equation}
Taking absolute values already gives \(\dim U_1\ge s\).

In fact \(U_1\) has at least \(s\) invariant vectors for this
normalization. The scalar of each toral return after the same
local identifications is a ninth root of unity. Indeed nine
applications give the identity by the global intertwining
cocycle \cite[Theorem~7.2(a), (7.4)]{Arthur}, covariance under the
field automorphism, and triviality of rational torus changes of
representative. Thus every conjugate of their mean \(\epsilon\)
has modulus at most one. By \eqref{trace1},
\((\epsilon-1)/9\in\Z[\zeta_9]\), with every conjugate of modulus
at most \(2/9\). Taking its norm gives \(\epsilon=1\).
Writing \(S=s+\sum_{\lambda\ne\lambda_0}s_\lambda\), we have
\(\tr A=S\). If \(a_j\) is the multiplicity of \(\zeta_9^j\),
then \(\sum a_j X^j-S\) is divisible by \(X^6+X^3+1\).
Hence \(a_0-S=a_3=a_6\), proving the assertion.

\section{Comparison after the marked types disappear}\label{secondcyc}

Over \(K\) all the local components in question are principal series.
An average killing the proper endoscopic terms, as in
\lrf{localmatch}, is no longer available. We exploit instead the
fact that \(n\) is prime to \(30\). This condition allows us to
pair every elliptic datum in the cyclic problem with a datum in
the ordinary problem, with the same coefficient and the same stable
trace. The prime seven dividing the Weyl order is allowed.

\subsection{Matching the whole endoscopic side}\label{alldata}

Let \(E/D'\) be a cyclic extension of totally real fields of
degree \(c\) prime to \(30\), totally tamely ramified at its
ramified finite primes. Write \(\tau\) for a generator.

\begin{proposition}\label{secondcompare}
Compare the twisted discrete distribution for
\(\Res_{E/D'}G_E\rtimes\tau\) with the ordinary discrete distribution
for \(G_{D'}\). Use spherical zero parameter at infinity and a
specified field-invariant spherical system outside ramification.
At each ramified prime use the twisted translations of \lrf{ramlemma},
allowing sums of the indicated unit characters. On the ordinary
side use their full norm transfers and sum over all preimages of
the spherical system. The two distributions agree, including after
constant coefficient extraction.
\end{proposition}

\begin{proof}
Write a defining twisted element as a tuple followed by the shift
and let \(s_0\) be the ordered product, up to conjugacy.
Projection identifies its centralizer with \(C_{\wh G}(s_0)\).
The latter is connected. The dual ambient center is trivial. As in
the Weil lift calculation of \sect{flags}, after removing a shift
power the lift acts by an element of this centralizer. Thus the
action on its center is trivial. Ellipticity is equivalent to
finiteness of that center, or to full rank of the roots trivial
on \(s_0\). The connected centralizer together with the specified
Weil cosets determines the datum.

Represent \(s_0\) in the closed fundamental alcove. This is
possible since it lies in the finite center of its centralizer.
The affine walls through the point span its trivial-root subsystem.
Full rank therefore puts it at a vertex. The origin gives one and
the other vertices have orders dividing the respective highest-root
coefficients
\[
                         2,3,4,6,5,4,3,2
\]
in the numbering of \sect{levi}, since the coweight lattice is
the coroot lattice. In particular there is a unique \(t_0\) in
\(\langle s_0\rangle\) with \(t_0^c=s_0\), and
\(C_{\wh G}(t_0)=C_{\wh G}(s_0)\).

Conjugate the twisted element to \(\Delta(t_0)\rtimes\tau\)
by successive powers of \(t_0\), central in the common centralizer.
All field permutations commute with this representative, and the
diagonal embedding with direct Weil section is available. Pair it
with the ordinary datum labelled by the \emph{product} \(s_0\),
as in \cite[Appendix A.1.3--4]{KottAppendix}. This is a bijection.
An equivalence conjugates products and conversely a conjugator of
the products conjugates the chosen roots. The same argument identifies
the self-equivalences modulo inner automorphisms. The two
coefficients in \cite[\S5.1]{MWVI} agree because the ambient centers
and split central spaces vanish and the receiving group is identical.

We check the test functions for each paired datum, say of group \(Y'\).
\begin{itemize}
\item At ordinary primes the two Satake operations commute. At a
prime of residue degree \(f\), restriction along the diagonal
embedding uses the product around a cycle. This is ordinary dual
inclusion followed by the \(f\)-th power. Each lower \(Y'\)-system
has one image in \(G\), so summing over all preimages on \(G\)
counts it once, even when several preimages have the same power.
The same assertion applies to systems occurring only on the
endoscopic side of \eqref{stab}.
\item At a real place the cycle splits. Conjugating the constant
tuple back to \((s_0,1,\ldots,1)\) fixes the diagonal centralizer
and commutes with the local Weil action. Convolution leaves
ordinary transfer for \(s_0\). No comparison of the real factors
for two different labels is needed.
\item At a ramified place the translation forces the norm
centralizer to be split and regular. The extra pairing in cyclic
transfer is one. In the notation of \cite[Appendix A.1.6--10]{KottAppendix}
the invariant for a split norm pair can be represented by
\((1,\delta)\) with \(\delta\) in the split torus upstairs.
The direct section and constant representative give
\((1,\Delta(t_0))\) on the dual side. Its component in the fixed
split dual torus is trivial because that torus is connected.
Equivalently the conjugating cocycle is trivial and the section has
trivial character. This remains one in the corrected pairing
\cite[\S5.6]{KS}. The discriminants and transported densities
therefore give exactly \lrf{ramlemma} followed by the ordinary
chamber sum with the \(Y'\)-lengths.
\end{itemize}

The common rational normalization of \sect{measures} applies to
each of these pairs. Thus the stable summands agree individually.
Applying \eqref{stab} on both sides gives the proposition. No
vanishing of proper stable spectra is required.
\end{proof}

\subsection{Following a prescribed representation up the tower}\label{follow}

Take \(E=D_j\), \(D'=D_i\), \(i\mid j\mid n\).
The ramification for a nontrivial step is just at the marks above
the original rational primes. At each choose \(\Pi_F\) and in
every lower field use its norm as uniformizer. In particular the
prescribed characters are trivial there.

Here is the action in \thf{fieldsresult}. On \(I(\chi_j)\)
use transport preserving the spherical vectors at the ordinary
places. On ramified inductions use field pullback in the compact
picture. Each inducing character is invariant under the field
group over \(K\) by abelian reciprocity. The group acts trivially
on the pro-unipotent Iwahori invariants, since those functions
are determined by residue flags and the extension is totally
ramified. These maps compose, giving an action on the model.
On \(U_j\) take field pullback on automorphic functions and
remove this model action, that is, act by conjugation on the
space of maps. This is an honest action of \(\Gal(D_j/K)\).

\begin{proposition}\label{inequality}
For \(i\mid j\) and every generator \(\tau\) of
\(\Gal(D_j/D_i)\) one has
\[
                      \tr(\tau\mid U_j)\ge\dim U_i .
\]
\end{proposition}

\begin{proof}
For \(i=j\) this is equality. Otherwise keep the \emph{single}
upper good system of \(\chi_j\). At each ramified prime sum the
upper translations over the distinct members of the Weyl orbit
of the compact character of \(\chi_j\). Apply \prf{secondcompare}
and take the constant coefficient divided by \(|W_G|\) at each
such place. Each upper character factors through the local
\(\Gal(F/D_j)\) on units. It extends to \(\Gal(F/D_i)\)
coordinate by coordinate, since the latter is cyclic. Pullback
on characters by norm corresponds to restriction to the subgroup.
All extensions occur in \lrf{ramlemma}, and different upper
characters have disjoint sets of extensions. The union downstairs
is Weyl invariant and contains the character of \(\chi_i\).

Together with the uniformizer conditions, this selects on both
sides full irreducible inductions with cyclic unitary parameter.
By \eqref{jac} every allowed induction has total weight one,
including for a singular compact character. The normalization
counts repeated Jacquet weights while the tests use just the
distinct characters. Upstairs the field action on the finite
flag model is trivial, so the surviving cuspidal contribution is
exactly \(\tr(\tau\mid U_j)\). Downstairs it is a sum of ordinary
cuspidal multiplicities including \(\dim U_i\).

It remains to compare the noncuspidal contributions. On both
sides all good classes have finite order, and those at primes
splitting completely in \(F\) are trivial. For the lower side this
uses that the residue degree for the step is one at such a prime.
Apply \prf{obstruct} using the \emph{whole} extension from each
field to \(F\). Only toral inducing data need consideration.
As in \sect{orbit}, the toral characters on either side factor
through the respective cyclic groups up to \(F\), by the power
condition and Chebotarev. In particular they are invariant under
field transport over \(K\).

For a nontrivial such character, the image of a generator has
order prime to \(30\). The alcove calculation in \sect{alldata}
shows that its trivial roots have rank less than eight. Its Weyl
stabilizer is generated by reflections in these roots, hence has
a common nonzero fixed direction. Thus no return is regular.
If \(j<n\), the prescribed upper character has nontrivial
generator image \(t^j\), detected also at good places by Chebotarev.
Consequently the trivial toral character contributes on neither side.

For \(j=n\) the trivial toral terms do occur and must cancel.
The rational Weyl and determinant factors \eqref{weyl} are the
same. For a simple inversion the scalar on the global spherical
line is the value at zero of the ratio
\(\Lambda_{D'}(z)/\Lambda_{D'}(1+z)\), namely \(-1\)
by the opposite residues of the completed Dedekind zeta function.
This is the spherical intertwining calculation
\cite[Ch.~5]{Euler} with the archimedean factors included.
A discriminant power proportional in the exponent to \(z\)
has limit one. The same calculation holds over \(E\).
Taking a regular approach to zero in a reduced product gives
\(\det(v)\) on both sides. After separating field transport the
operator is scalar also on the finite Iwahori spaces by local
irreducibility, and the spherical real lines are unchanged.
The extracted translation weights agree. Thus the trivial toral
terms cancel return by return, leaving the asserted inequality.
\end{proof}

For a nongenerator take its fixed intermediate field and apply
\prf{inequality} there. Dimensions are nondecreasing up a chain
because a unitary trace has modulus at most the dimension.
Averaging over the group now gives
\(\dim U_j^{\Gal(D_j/D_i)}\ge\dim U_i\).
Together with \sect{recover} this proves \thf{fieldsresult}.
The argument compares multiplicities without constructing a
base change map on the vector spaces.

\subsection{What the pole orders measure}\label{polesend}

Let \(S\) contain the archimedean and ramified places, using its
inverse image in higher fields. The incomplete adjoint product of
\(I(\chi_j)\) is a product of finite-order Hecke \(L\)-functions.
The zero weight accounts for eight trivial characters. Each root
\(\alpha\) contributes the character taking a generator to
\(\alpha(t^j)\). Nontrivial characters have finite nonzero value
at one, equivalently by the factorization of the Dedekind zeta
function of the cyclic extension and holomorphy. Hence
\[
              \operatorname{poleord}_{1} L^S(z,I(\chi_j),\Ad)
                     = 8+\#\{\alpha:\alpha(t^j)=1\}.
\]
For \(n=133\) the nonzero exponents at \(j=7\) occur 13 times
each modulo 19, and those at \(j=19\) occur 28 times each modulo
seven. Indeed the exponents are \(h^a-h^b\) for ordered distinct
indices and \(\pm(h^a+h^b+h^c)\) for unordered triples, reduced
modulo \(n/j\). Counting them gives the following identities,
also checked by \texttt{verify.py}:
\[
\begin{array}{c|c|c}
 j&L^S(z,I(\chi_j),\Ad)&\text{pole order}\\ \hline
 7   &\zeta^S_{D_7}(z)\,\zeta^S_F(z)^{13} & 14\\
 19  &\zeta^S_{D_{19}}(z)^{52}\,\zeta^S_F(z)^{28} &80\\
 133 &\zeta^S_F(z)^{248} &248
\end{array}
\]
For \(n=247\) the indices \(1,13,19,247\) give the same orders
\(8,14,80,248\). At order thirteen the nontrivial characters
come in two groups of six with multiplicities one and 27, so the
middle zeta factorization changes.

These implications pinpoint the remaining difficulty. The local
Euler products are exactly the ones for the inducing data whether
or not those same local representations occur cuspidally.
A pole computation alone cannot distinguish the two possibilities.
Even the trace inequalities allow the same extra trivial field
representation at every stage. An independent bound on a cuspidal
multiplicity or on one of these poles would supply information
which the differences of multiplicities cannot see.

\section*{Verification}

The accompanying \texttt{checks/} directory contains the programs
and expected output. From that directory run \texttt{python3 -IB verify.py}.
The script checks the field examples, the two root models, the
seven columns of \sect{levi}, the Fourier calculation and the
adjoint exponents. It runs \texttt{vertices.py} for \eqref{frac}
and \texttt{flags.py} for a small test of the norm direction in
\lrf{finitelemma}. The latter uses all 657 flags for
\(\GL_3(\F_8)\) over \(\F_2\) and representatives of six norm
classes. This tests the convention outside the sufficient
large-characteristic range of the proof. No computation counts
automorphic representations.

An independent AI review of the research notes dated 30 December
2026 examined the mathematics and repeated the finite calculations.
It proposed the common enlargement for both proper groups, the
seven-diagram reduction and the individual intermediate-field
comparison used here. The review preceded this manuscript and did
not cover its exposition. The external stabilization results,
including the geometric proof underlying \cite{HD}, were taken as
inputs. There is no formal verification of the theorems here.

\end{document}